\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem*{definition}{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\Id}{\mathrm{Id}}

\newcommand{\dd}{\mathrm d}
\newcommand{\pa}{\partial}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\allowdisplaybreaks[2]
\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Ran}{\operatorname{ran}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\U}{\mathcal U}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\HS}{\mathrm{HS}}

\hypersetup{pdfauthor={Yangcheng Li},pdftitle={When Do Quantum Systems Admit a Common Classical Time?},pdfsubject={Conditional clock channels, macroscopic random time and critical Ising fluctuations},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries When Do Quantum Systems Admit\\[.14em] a Common Classical Time?}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
When does a quantum reference give the same law of elapsed time to every probe? For a finite environment with conditional generator $G+eR$, a single positive reading on an open energy band admits a common time law exactly when $G$ and $R$ commute on the reducing subspace generated by the initial state. We give an exact three-level distance test. A positive square-root generator admits only a decoupled zero-time exception. For extensive local models on $N$ sites in dimension $d$, we construct one increasing random path that approximates all bounded probe protocols, including feedback. The error is $O_h(T(1+T)^{d+1}/N)$ on a window of length $T$, independently of the number of interventions. A time-independent local construction shows that the scale $N^{1/(d+2)}$ is sharp for unrestricted preparations. We characterize determinism by concentration and prove a separate ground-state comparison without a gap. At the critical Ising scale $t=uN^{1/8}$, the calibrated channels converge to a non-Gaussian law with error $O(N^{-5/8})$. We compute the leading finite-size correction to every even moment of the static law.
\end{abstract}


\section{Introduction}

Consider two transitions with the same energy gap. A clock whose elapsed time has a probability law independent of the probe predicts exactly the same coherence factor for both transitions. A quantum reference can give different answers. The absolute probe energy can influence the subsequent reference dynamics, even though a scalar time would be sensitive only to the gap.

We study this question for a specified family of conditional quantum evolutions. A material coordinate $T$ labels the readings. A second system, called the probe, has Hamiltonian $H$. We ask whether the change from one reading to another acts on every probe as evolution by $H$ for a single elapsed time, possibly random. The distinction between one probe and a family is crucial. At a single reading every dephasing factor of a two-level probe can be fitted by a classical phase distribution.

Three questions organize the paper.
\begin{enumerate}
\item Which finite preparations admit a common law, and what is the smallest probe that can rule it out at a single reading?
\item Can a common increasing path approximate an entire sequence of interventions when no exact law exists at finite volume?
\item How long does a deterministic clock remain accurate when a physical rate density fluctuates at a critical point?
\end{enumerate}

\subsection{Results and scope}

For a finite reference environment the affine energy pencil $G+eR$ gives a complete answer in terms of the occupied subspaces of $R$. Theorem~\ref{thm:affine} uses an open energy band and one fixed reading. Theorem~\ref{thm:three} gives the exact diamond distance for an equally spaced three-level probe. Section~\ref{sec:grid} shows why prescribing the spacing can invalidate that test and how a longer ladder restores it. The square-root pencil $\sqrt{A^2+2eB}$ has intrinsic energy curvature, even when $A$ and $B$ commute. Theorem~\ref{thm:root} identifies its only exception.

The large-system results use a finite-range spin model with $N$ sites. The branch curvature becomes small for bounded probe energies. We construct a probability law on paths already at finite $N$. It works uniformly for arbitrary finite strings of probe operations, with no factor counting the operations in the error (Theorem~\ref{thm:path}). For $N$ sites in spatial dimension $d$ the fixed-window error is of optimal order $N^{-1}$. The construction works up to $T=o(N^{1/(d+2)})$. Theorem~\ref{thm:duration} gives a matching obstruction using two separated interactions with a three-level probe. The reference evolves autonomously between and during the interactions. Determinism is a further requirement. Theorem~\ref{thm:concentration} separates concentration from convergence of a calibration, and Theorem~\ref{thm:phase} identifies the limiting path law for restrictions of a translation-invariant state.

Theorem~\ref{thm:freeze} bounds the error of using a static ground-state distribution by $C_h(t+t^2+t^3)/N$ without a spectral gap. For the critical quantum Ising chain we prove a quantitative lattice limit for all magnetization moments. Theorem~\ref{thm:ising} then gives the entire crossover of the probe channel on the scale $N^{1/8}$, including strict loss of coherence throughout that scale.

The clock coordinate, choice of branch, initial product preparation, and available controlled couplings are inputs. We do not identify the rate with a coordinate lapse in gravity. The question is whether an operator-valued comparison in a given model can be replaced by a scalar clock shared by different probes.

\subsection{Relation to previous work}

The conditional description of dynamics and the choice of frequency sector for quadratic clocks have been studied in relational quantum mechanics \cite{hoehntrinity,hoehnquadratic}. Interacting clocks, gravitational entanglement and temporal localization provide related motivations \cite{SA,castroclocks,castrolocal}. Our comparison keeps the reference preparation fixed as the probe varies.

Classical simulation of qubit dephasing \cite{CJ} and Hamiltonian-ensemble descriptions \cite{Chen} allow questions different from the one posed here. We prescribe the generator $H$ itself and require one scalar law for an open set of energies. Sza\'nkowski and Cywi\'nski \cite{SC} analyze noise representations that are independent of the context of the open system. Commuting environmental dynamics provide an important sufficient case there. Our finite-dimensional converse concerns a particular affine pencil, a single positive time and the part of the environment reached from a specified state. The Toeplitz representation used for the three-level test is classical \cite{YX}.

Goswami et al.\ \cite{Goswami} give a Hamiltonian condition for multi-time mixed-unitary processes and construct dilations for that class. A mixture of unitary sequences can use generators other than the prescribed $H$. The distinction already appears for scalar $A,B>0$. The square-root model then has unitary evolution with no environmental memory, yet has no common time on an open band by Theorem~\ref{thm:root}. Failure of our test alone therefore does not certify quantum memory.

Classicality also appears in tests of Kolmogorov consistency for repeated measurements \cite{LC,STM}. Here interventions may change subsequent probe statistics. The requirement is that a single external path law reproduce the joint output of each chosen protocol, with its interventions retained. Witzel, Young and Das Sarma \cite{Witzel} approximate spin baths by Gaussian noise in a regime of weak back-action. Our paths need not be Gaussian and our bound is uniform in the initial reference state. The macroscopic proof uses spin locality \cite{nachtergaelesims,hastingskoma} and commuting variables on a larger space. The target is an output error, distinct from approximation by commuting matrices on the original space \cite{ogata}. The lower bound uses established spin-transfer and Hamiltonian computation techniques \cite{Christandl,Caha,Nagaj} to implement incompatible readings under a local, time-independent generator.

For the Ising chain \cite{pfeuty}, Lamacraft and Fendley \cite{lamacraftfendley} obtained the non-Gaussian critical distribution and its ordered continuum correlations. The background correction in finite-size scaling \cite{CPV} predicts a relative exponent $2-z-\eta=3/4$ for the equal-time sum. We derive the distribution directly from the periodic lattice, evaluate the signed background coefficient and prove an expansion with a summable remainder at all moment orders. For qubit decoherence under longitudinal coupling see \cite{Vicari}. Here the static coupling to the spin sum is of order $1/N$, and we compare full controlled outputs at $t=O(N^{1/8})$.

This article develops Sections 19--21 of Volume~1 (C004, results R0097--R0111) of \cite{RD}, which contain the stationary faithful obstruction, the quadratic stability estimate, a subsequential path limit, the phase criterion and the Ising duration exponent. Here we remove the restrictions on the finite preparation, quantify the minimal probe test, construct a common finite-volume path for controlled protocols and strengthen the ground-state and critical limits.

\section{Conditional channels and the finite classification}\label{sec:finite}

\subsection{What the readout means}

Let the environment be $\C^n$ with density matrix $\rho$, the probe finite dimensional with $H=\sum_j e_j P_j$, and $\hbar=1$. For the affine model choose Hermitian $G$ and $R>0$. The constraint on histories is
\[
                 P_T+G\otimes I+R\otimes H,\qquad P_T=-\ii\pa_T .
\]
Evaluation at a fixed reading defines the inner product on histories. On the real line the histories solving the constraint are generalized solutions. The physical Hilbert space in this model is the initial-data space. In the chosen branch of either model let $K(e)$ be the generator at energy $e$, write $U_e(t)=\exp(-\ii t K(e))$ and let $t\ge0$ be a difference of reference readings. Product preparation $\rho\otimes\sigma$ gives the probe channel
\begin{equation}\label{eq:echo}
 P_j\Phi_t^H(\sigma)P_k=F_t(e_j,e_k)P_j\sigma P_k,\qquad
 F_t(e,f)=\tr(\rho U_f(t)^*U_e(t)).
\end{equation}
This follows by resolving the joint propagator in the projections $P_j$. The echo matrix is positive semidefinite with diagonal one, by the Gram representation using $U_e\sqrt\rho$ in Hilbert--Schmidt space with the corresponding conjugation convention.

\begin{definition}
Fix a nonempty open interval $I$ in the energy domain and $t>0$. A \emph{common random time} is a probability law $\mu_t$ on $\R$ such that for every finite probe with spectrum in $I$,
\begin{equation}\label{eq:common}
 \Phi_t^H=\int\U_\tau^H\,\dd\mu_t(\tau),\qquad
 \U_\tau^H(\sigma)=e^{-\ii\tau H}\sigma e^{\ii\tau H}.
\end{equation}
It is deterministic if $\mu_t$ is a point mass. We initially allow signed values of elapsed time to make the obstruction as strong as possible. A common path must also reproduce the joint outputs of controlled protocols, as defined in Section~\ref{sec:macro}.
\end{definition}

A change $H\mapsto H+bI$ at fixed $G,R$ adds $bR$ to the environmental generator. The tests require the ability to change this coupling. Relabeling energy zero while compensating in $G$ does not perform the test. Initial correlations chosen separately for different probe inputs are excluded. Throughout, the diamond norm is the completely bounded trace norm, with maximum distance two between channels.

\subsection{One reading on an open band}

For $K(e)=G+eR$ let $P_r^R$ be the spectral projections of $R$ and define
\begin{equation}\label{eq:W}
 W_r=\bigcap_{k=0}^{n-1}\ker\big((R-rI)G^k\big),
             \qquad W=\bigoplus_{r\in\spec R} W_r .
\end{equation}
By Cayley--Hamilton, $W_r$ is the largest $G$-invariant subspace inside the eigenspace of $r$. These subspaces reduce both operators.

\begin{theorem}[Common time at a single reading]\label{thm:affine}
For any density matrix $\rho$, any $t>0$ and any nonempty open energy interval, the following are equivalent.
\begin{enumerate}
\item A common random time exists.
\item $F_t(e,f)$ on the interval depends only on $e-f$.
\item $\Ran\rho\subset W$.
\item $G$ and $R$ commute on the smallest common reducing subspace containing $\Ran\rho$.
\end{enumerate}
The common law is unique even from the open band. It is
\begin{equation}\label{eq:law}
                 \sum_r\tr(\rho P_r^R)\,\delta_{tr}.
\end{equation}
The same random rate works at all readings and for arbitrary probe-only interventions. Determinism holds precisely when $\Ran\rho\subset W_r$ for one $r$. For faithful $\rho$ the criterion is $[G,R]=0$.
\end{theorem}

\begin{proof}
The first condition implies the second by \eqref{eq:common}. The third and fourth are equivalent by simultaneous diagonalization on the reducing subspace. On $W_r$ the time evolution splits into the environmental evolution and the probe evolution at rate $r$. Any probe-only operation preserves the direct-sum decomposition. The partial trace kills coherences between distinct summands. Thus the third condition gives \eqref{eq:law}, including the assertion about interventions.

Assume the second condition. The function $(\pa_e+\pa_f)F_t(e,f)$ is real analytic and vanishes on an open square. It vanishes on all of $\R^2$. Set $v=\sqrt{\rho}$ and $v_e=U_e(t)v$. On the span of the $v_e$, the maps $v_e\mapsto v_{e+b}$ preserve the Gram matrix. Hence they define a continuous unitary representation of $\R$ on a finite-dimensional space. Its spectral decomposition gives a finite sum
\begin{equation}\label{eq:finiteexp}
                         v_e=\sum_\lambda e^{-\ii e\lambda}D_\lambda .
\end{equation}

For $z$ near zero let $P_r(z)$ be the spectral projection of $R+zG$ onto the cluster near $r$. The resolvent contour integral makes this projection analytic across zero, including degenerate $r$. The singularity in
\[
                 L_r(z)=z^{-1}(R+zG-rI)P_r(z)
\]
is removable. Consequently for large positive $e$,
\[
             v_e=\sum_r e^{-\ii etr} C_r(1/e),\qquad
             C_r(z)=e^{-\ii tL_r(z)}P_r(z)v .
\]
A finite sum of distinct real frequencies with amplitudes analytic in $1/e$ near zero has a unique such expansion. Indeed, if the sum vanishes, keep the first nonzero common Taylor order and multiply by the corresponding power of $e$. The resulting constant-coefficient exponential sum tends to zero. Its mean squared Hilbert--Schmidt norm over $[M,2M]$ tends to the sum of the squared coefficient norms, a contradiction. Comparison with \eqref{eq:finiteexp} shows that only $\lambda=tr$ occur and $C_r(z)=D_{tr}$ is constant, allowing zero coefficients.

Every column of $D_{tr}$ belongs to
\[
                 L=\bigcap_{0<z<z_0}\Ran P_r(z).
\]
By continuity $R|_L=rI$. If $x\in L$, both $x$ and $(R+zG)x$ lie in $\Ran P_r(z)$ for each such $z$. Hence $Gx\in L$, giving $L\subset W_r$. At $e=0$ in \eqref{eq:finiteexp}, $e^{-\ii tG}v=\sum_r D_{tr}$. Since $W$ reduces $G$, the preparation has range in $W$.

Finally, agreement of characteristic functions on an interval around zero determines the particular finite law \eqref{eq:law} even among arbitrary probability measures. If its distinct atoms are $x_j$, take the expectation of
\[
                   \prod_j |e^{\ii s x}-e^{\ii s x_j}|^2
\]
under any competing law. For all sufficiently small $s$ only known frequencies occur, so this expectation is zero. Integrating over such $s$ shows the law is supported on the $x_j$. Linear independence of the corresponding exponentials fixes their weights.
\end{proof}

\begin{remark}
For one fixed probe with at least two levels, unitarity at an isolated reading can be a revival. Unitarity throughout a nontrivial time interval already implies $\Ran\rho\subset W_r$ for a single $r$. Indeed equality in Cauchy--Schwarz for a pair $e\ne f$ gives $U_e(t)v=e^{-\ii\theta(t)}U_f(t)v$. Differentiation shows that the columns of $U_f(t)v$ lie in the eigenspace of $R$ at $\theta'(t)/(e-f)$. This continuous spectral value is constant. The span of those columns over the interval is invariant under $G+fR$ by differentiation, hence under $G$. It also contains the initial range by analytic continuation.
\end{remark}

\subsection{A minimal single-probe witness}

For an equally spaced probe $H=\diag(x,x+q,x+2q)$ with $q>0$, write
\[
         a=F_t(x+q,x),\qquad b=F_t(x+2q,x+q).
\]
For this probe alone the fitting measure may be chosen freely.

\begin{theorem}[Three-level distance]\label{thm:three}
For any channel of the form \eqref{eq:echo} on these levels,
\begin{equation}\label{eq:three}
        \inf_{\mu}\left\|\Phi_t^H-\int\U_\tau^H\,\dd\mu(\tau)\right\|_\diamond
                          =\frac{|a-b|}{2}.
\end{equation}
A minimizing law can be supported on at most three nonnegative times. For the affine pencil and the square-root pencil of Section~\ref{sec:root}, whenever a common law fails at $t$, almost every such triple in any open subband detects the failure. Two levels never suffice in a single fixed-probe experiment at one reading.
\end{theorem}
\begin{proof}
A fitted law has a common adjacent factor $c$. The same input works against every candidate. Use $\psi=(1/2,1/\sqrt2,1/2)^{\mathsf T}$ and a Hermitian observable with upper entries $O_{12}=z/\sqrt2$, $O_{23}=-z/\sqrt2$, $O_{13}=0$ and zero diagonal. For $|z|=1$ the norm is one. The measured mean is zero for every fitted law and $\tfrac12\Re(z(a-b))$ for the true channel. Choosing the phase of $z$ gives the lower bound. If $C$ is the echo matrix and $J$ reverses the three indices, the average of $C$ and $J\overline C J$ is positive semidefinite Toeplitz. It preserves the outer coherence and averages the adjacent ones. In a Gram realization the shift from the first two vectors to the last two preserves inner products, so it extends to a unitary on their full span. Its spectral measure in the initial vector gives the claimed law, choosing phases modulo $2\pi/q$.

The remaining Schur multiplier has only the two adjacent edges and their conjugates, of modulus $|a-b|/2$. A diagonal output unitary removes the phases. After division by the common modulus if nonzero, this is $(\Id-\Ad_{\diag(1,-1,1)})/2$, of diamond norm at most one. This proves equality.

For either pencil the kernel is analytic on the connected energy domain. Put $f(x,q)=F_t(x+q,x)$. If $f(x+q,q)=f(x,q)$ on all triples of an open band, expand $f=\sum_{k\ge0}f_k(x)q^k$ locally at $q=0$. Successive coefficients give $f_k'(x)=0$ by induction. Thus $(\pa_e+\pa_f)F_t=0$ first locally and then everywhere. Theorem~\ref{thm:affine} or the proof of Theorem~\ref{thm:root} gives a common law. Otherwise the squared discrepancy is a nonzero real analytic function, whose zeros have area zero. For two levels any point in the unit disk is the mean of unit phases at that gap.
\end{proof}

One may fix two triples in advance for a given nonclassical system and detect the obstruction at \emph{every} $t>0$. Choose the first to work at one reading. Analyticity in $t$ leaves at most countably many missed positive readings. At each missed reading the bad choices for the second triple have area zero. This argument uses failure at every positive reading, which holds in both classifications.

\begin{corollary}[A finite test independent of the matrices]\label{cor:uniform}
Fix a positive integer $n$ and an open band. Almost every list of $2n^2-1$ equally spaced triples in the band detects every nonclassical affine model of dimension $n$ at every positive reading. The triples in the list may have different gaps and centers.
\end{corollary}
\begin{proof}
Absorb the reading into $tG,tR$ and work at reading one. Diagonalize $R$, then use diagonal unitary phases to make all first-row entries of $G$ real, also allowing zero entries. Subtract scalar multiples of the identity from $R,G$. These changes preserve vanishing of the adjacent difference. The real dimension of the resulting parameter space, including a Hermitian trace-one $\rho$, is at most $p=(n-1)+(n^2-n)+(n^2-1)=2n^2-2$. Positivity restrictions can be dropped for this dimension bound. Let $D(\theta,x,q)=|a-b|^2$ in these coordinates. At a zero for a nonclassical parameter $\theta$, some derivative in the two sampling variables has finite first nonzero order. Therefore some lower derivative vanishes there with nonzero sampling gradient. For $m$ triples, choose one such vanishing derivative per triple. Their gradients are independent in the respective sampling coordinates. The joint incidence set is covered by countably many smooth charts of dimension at most $p+2m-m$, using the implicit function theorem and a countable choice of derivatives. If $m>p$ its projection to the $2m$ sampling coordinates has measure zero. This is a sufficient list size, with no assertion of numerical conditioning or optimality.
\end{proof}

\subsection{A susceptibility and an example}

The algebraic criterion has a useful quantitative form for stationary $\rho$. Define
\[
 R(s)=e^{\ii sG}Re^{-\ii sG},\quad X(t)=\int_0^t R(s)\,\dd s,\qquad
 \|Y\|_\rho^2=\tr(\rho Y^*Y).
\]
For a bias $b$ let $X_b$ use $G+bR$ in place of $G$. Differentiating $U_b^*U_{b+q}$ at zero gap gives $-\ii X_b(t)$. Differentiating unitarity a second time gives
\[
 \chi_b(t)=\lim_{q\to0}\frac{2(1-\Re F_t(b+q,b))}{q^2}
            =\tr(\rho X_b(t)^2).
\]
In fact $X_b(t)\to tR$ in norm. For $b\ne0$, conservation of $G+bR$ bounds the change of the conjugated $R$ by $2\|G\|/|b|$. For $[\rho,G]=0$ this yields
\begin{align}
 \lim_{b\to\infty}\chi_b(t)-\chi_0(t)
 &=\tfrac12\int_0^t\!\!\int_0^t\|R(s)-R(u)\|_\rho^2\,\dd s\,\dd u\notag\\
 &=t^2\sum_{a,c}p_a|R_{ac}|^2
       \left[1-\sinc^2\!\left((g_a-g_c)t/2\right)\right]\notag\\
 &=\tfrac{t^4}{12}\|[G,R]\|_\rho^2+O(t^6),\label{eq:defect}
\end{align}
where $G,\rho$ have simultaneous diagonal entries $g_a,p_a$ and $\sinc x=\sin(x)/x$ by continuous extension. The second line follows by integrating each entry. For faithful stationary states the defect is strictly positive for every $t>0$ when the matrices do not commute. For singular states it may miss couplings away from the initial range, which is why \eqref{eq:W} uses all the indicated powers. For example, take $G=\diag(0,0,1)$, $R=3I+E_{12}+E_{21}+E_{23}+E_{32}$ in matrix units and $\rho=E_{11}$. The defect vanishes at every reading. Yet no eigenvector of $R$ is an eigenvector of $G$, so $W=0$.

For $G=\omega X$, $R=rI+sZ$, $r>s>0$, $\rho=I/2$ with Pauli matrices $X,Z$, the mean rate is $r$ but the defect for $\omega\ne0$ equals
\[
                      s^2\left(t^2-\frac{\sin^2(\omega t)}{\omega^2}\right)>0.
\]
At $\omega=0$ the same preparation gives a classical mixture of two rates $r\pm s$.

\section{Stability and quadratic clocks}\label{sec:root}

\subsection{Sharp deterministic approximation}

For the affine pencil put $r(s)=\tr(\rho R(s))$, $\sigma(s)=\|R(s)-r(s)I\|_\rho$ and $\tau(t)=\int_0^t r(s)\,\dd s$.

\begin{theorem}[Sharp variance bound]\label{thm:variance}
For $h=\|H\|$ and $x=h\int_0^t\sigma(s)\,\dd s$,
\begin{equation}\label{eq:sharp}
 \|\Phi_t^H-\U_{\tau(t)}^H\|_\diamond
              \le 2\sin^2(\min\{x,\pi/2\})\le\min\{2,2x^2\}.
\end{equation}
The first bound is attained for every $x$ in the class of finite probes and environments. It also bounds the output trace-norm error for the controlled protocols of Section~\ref{sec:macro}, using the mean path $\tau$ and $x=\int_0^t\|H(s)\|\sigma(s)\,\dd s$.
\end{theorem}
\begin{proof}
Purify $\rho$ to $\Omega$ and let $\psi$ be a pure probe input including ancillas. Use the interaction picture of $G$ and of the full mean-path probe evolution, including the common unitary dilations of the pulses. Its residual generator is
\[
 V(s)=(R(s)-r(s)I)\otimes\widetilde H(s),\qquad
 \|\widetilde H(s)\|=\|H(s)\|.
\]
For $P=|\Omega\rangle\langle\Omega|\otimes I$, one has $PVP=0$ and
$\|(I-P)VP\|=\sigma(s)\|H(s)\|=:v(s)$. Decompose the evolving vector as $\Omega\otimes m(s)+q(s)$ with $Pq=0$. Then $m(0)=\psi$, and almost everywhere
\[
 \|m'(s)\|\le v(s)\|q(s)\|,\qquad
 \frac{\dd}{\dd s}\|q(s)\|\le v(s)\sqrt{1-\|q(s)\|^2}.
\]
The diagonal block on $P^\perp$ generates a norm-preserving evolution. Integrating up to the first possible value $\|q\|=1$ gives $\|q(s)\|\le\sin(\int_0^s v)$ and $\|m(t)-\psi\|\le1-\cos x$ when $x\le\pi/2$. Tracing out the reference gives a state dominating $|m(t)\rangle\langle m(t)|$. The difference of the input projector and the output has trace zero and at most one positive eigenvalue. On a unit vector $\xi$, with $y=|\langle\xi,\psi\rangle|$, its quadratic form is at most
\[
               y^2-(y-1+\cos x)_+^2\le\sin^2 x.
\]
Taking twice the positive eigenvalue bound and optimizing over pure inputs with ancilla proves the claim. For larger $x$ use the channel norm bound two.

Take $G=0$, $R=rI+sZ$ and $\rho=I/2$. For $H=hZ$ the calibrated coherence is $\cos(2hst)$. A balanced superposition attains $2\sin^2 x$ for $x=hst\le\pi/2$. For $x>\pi/2$ use the two energies $\pm\pi/(2st)$ and add an unused energy $h$ to attain distance two.
\end{proof}

\subsection{The positive square-root branch}

Let $A\ge aI>0$, $B\ge0$. Consider
\[
 P_T^2-\Theta,\qquad
 \Theta=A^2\otimes I+2B\otimes H,\qquad
 K(e)=\sqrt{A^2+2eB}.
\]
We select $\ii\pa_T\Psi=\sqrt\Theta\Psi$ with the evaluation inner product. The sign and inner product are part of the model. A change to the opposite branch or a different rule for conditioning would require its own channel comparison. On the connected interval where $A^2+2eB>0$,
\begin{align}
 KK'+K'K&=2B,& KK''+K''K&=-2(K')^2,\label{eq:syl}\\
 R=K'(0)&=2\int_0^\infty e^{-sA}Be^{-sA}\,\dd s .\notag
\end{align}
For $K\ge mI>0$ the inverse of $Y\mapsto KY+YK$ is $X\mapsto\int_0^\infty e^{-sK}Xe^{-sK}\,\dd s$, a positive map of norm at most $1/(2m)$. In particular $K'\ge0$, $K''\le0$. On $|e|\le h$ with $m^2=a^2-2h\|B\|>0$,
\begin{equation}\label{eq:rooterror}
           \|K(e)-A-eR\|\le e^2\|B\|^2/(2m^3).
\end{equation}
Indeed $\|K'\|\le\|B\|/m$ and $\|K''\|\le\|B\|^2/m^3$. Comparison of propagators adds at most $th^2\|B\|^2/m^3$ to the first bound in \eqref{eq:sharp} computed with $G=A$.

\begin{theorem}[Exact obstruction for the square root]\label{thm:root}
At any $t>0$ on any nonempty open energy band in the positive domain, a common law exists if and only if
\[
                 \Ran\rho\ \subset\ \bigcap_{k=0}^{n-1}\ker(BA^k).
\]
In that case the unique law is $\delta_0$. In particular, if $B>0$ there is no such law, even for a one-dimensional environment.
\end{theorem}
\begin{proof}
Difference dependence of $F_t$ forces the following real analytic function to be constant on the band and therefore on the full positive domain:
\[
   \ii\pa_1 F_t(e,e)=
       \tr\left(\rho\int_0^t e^{\ii s K(e)}K'(e)e^{-\ii s K(e)}\,\dd s\right).
\]
The partial derivative is taken before restricting to the diagonal. No moment assumption on a putative law is needed. For $e>0$, $2B\le K(e)^2/e$, so \eqref{eq:syl} implies $0\le K'(e)\le K(e)/(2e)$, of norm $O(e^{-1/2})$. The constant must be zero. Positivity at $e=0$ and continuity in $s$ imply $R\sqrt\rho=0$. By the integral in \eqref{eq:syl}, $x\in\ker R$ exactly when $B^{1/2}e^{-sA}x=0$ for all $s\ge0$, equivalent to the displayed kernel criterion by Taylor expansion and Cayley--Hamilton. On that invariant subspace $K(e)=A$. This proves the converse, with uniqueness as in Theorem~\ref{thm:affine}.
\end{proof}

The limit $e\to\infty$ in the proof is analytic continuation inside the model. The three-level criterion in Theorem~\ref{thm:three} uses only energies inside the band. Curvature can therefore exclude an exact common law even if a commuting random rate gives a highly accurate approximation.

\subsection{What if the energy spacing is fixed?}\label{sec:grid}

The qualifier \emph{almost every} in Theorem~\ref{thm:three} refers to two variables. For an affine clock an entire line of triples can miss the obstruction. Fix $q,t>0$ and a noncommuting two-dimensional affine model with faithful state. Adjoin an independent maximally mixed two-state reference and put
\[
 G=G_0\otimes I,\qquad
 R=R_0\otimes I+I\otimes\diag(0,\pi/(tq)).
\]
The new echo is the old one times $(1+e^{-\ii\pi(e-f)/q})/2$. Both adjacent coherences vanish for \emph{every} triple of spacing $q$, but $[G,R]\ne0$.

\paragraph{A fixed-spacing test.}
Let $q>0$ be prescribed and consider the ladder $x,x+q,\ldots,x+(n+1)q$, assuming a nonempty open interval of allowed origins $x$. For any nonclassical affine model of dimension $n$ at fixed $t>0$, almost every such origin gives a non-Toeplitz echo matrix. For the square root, just the first three levels suffice at any prescribed spacing. Moreover, almost every list of $2n^2+1$ origins of the longer ladder works simultaneously for both families of dimension $n$ on the given band and for all $t>0$. A list works if at least one of its ladders detects the failure for each model and reading.

\begin{proof}
Write $v_x=U_x(t)\sqrt\rho$ and $f_j(x)=F_t(x+jq,x)$. If a positive-measure set of origins passes the Toeplitz test, analyticity gives $f_j(x+q)=f_j(x)$ for $1\le j\le n$ throughout the admissible domain. For the affine pencil, the large-$x$ expansion in Theorem~\ref{thm:affine} gives
\[
 f_j(x)\longrightarrow \sum_r p_r\zeta_r^j,\qquad
 p_r=\tr(\rho P_r^R),\qquad \zeta_r=e^{-\ii qtr}.
\]
Indeed the $C_r(0)$ are in mutually orthogonal eigenspaces and have squared norms $p_r$. Periodicity forces each $f_j$ to equal this constant. With $S_q$ denoting forward translation and $P(z)=\prod_{r\in\spec R}(z-\zeta_r)$, the Gram matrix of $v_x,\ldots,v_{x+nq}$ now gives
\[
            \|P(S_q)v_x\|_{\HS}^2=\sum_r p_r|P(\zeta_r)|^2=0 .
\]
The difference $v_x-\sum_r e^{-\ii xtr}C_r(0)$ satisfies the same recurrence and tends to zero at $+\infty$. It vanishes identically. Indeed any function tending to zero and satisfying $(S_q-\zeta)w=0$ with $|\zeta|=1$ vanishes. Apply this successively to the factors of $P$, including repeated roots. The resulting expansion gives difference dependence by orthogonality, hence a common law.

For the square root, $\|K'(x)\|=O(x^{-1/2})$ implies $f_1(x)\to1$ by Duhamel. Periodicity implies $v_{x+q}=v_x$ by equality in Cauchy--Schwarz. Its derivative is also periodic and tends to zero, so $v_x$ is constant. This gives the exceptional sector of Theorem~\ref{thm:root}.

Finally apply the incidence argument of Corollary~\ref{cor:uniform} to the sum of squared Toeplitz defects in the single sampling variable $x$. For the square root absorb the reading into $t^2A^2,t^2 B$, diagonalize $B$ and make the first row of $A^2$ real by diagonal phases. This leaves at most $n+(n^2-n+1)+(n^2-1)=2n^2$ real parameters. The radicands at the sampled energies must be strictly positive, an open condition. Taking the union of the two null sets proves the list assertion.
\end{proof}

The number of levels in this construction is an upper bound. The three-level witness still has the advantage of an exact norm formula when the spacing can be varied.

\section{A common random path at finite volume}\label{sec:macro}

\subsection{Local scaling and controlled observations}

Let $\Lambda_N$ have $N$ sites in $\mathbb Z^d$ or a periodic box, with fixed finite site dimension and uniformly bounded Hermitian densities of uniformly bounded support radius about each site. Put
\begin{align}
 a_N&=N^{-1}\sum_x a_x,\qquad A_N=Na_N,\qquad
                    0<a_-I\le a_N\le a_+I,\notag\\
 b_N&=N^{-1}\sum_x b_x,\qquad B_N=Nb_N,\qquad
                    0<b_-I\le b_N\le b_+I.\label{eq:local}
\end{align}
No translation invariance or stationarity is imposed here. Define
\[
 \{a_N,R_N\}=2b_N,\quad R_N(s)=e^{\ii sA_N}R_N e^{-\ii sA_N},
 \quad r_-=b_-/a_+,\qquad r_+=b_+/a_- .
\]
The braces denote an anticommutator. The positive integral in \eqref{eq:syl} gives $r_-I\le R_N(s)\le r_+I$.

On a reference window $[0,T]$ start from a product of $\rho_N$ with the joint probe and memory input. Use the positive branch with piecewise constant probe Hamiltonians $H(s)$ of norm at most $h$, where $a_-^2>2hb_+/N$. A protocol may include an arbitrary finite memory, a finite partition of the window and instantaneous probe and memory operations at its nodes. Outcome records are retained. A choice of a later Hamiltonian based on a recorded outcome can be represented by a block diagonal control. All operations have a common unitary dilation with additional probe memory. We compare the unconditional final states including the records, uniformly over input states and ancillary systems. This controls their trace distance in the convention of the full trace norm. A bound after dividing by an arbitrarily small postselection probability is not implied.

The environment is never manipulated directly. Each change of probe Hamiltonian specifies the next conditional generator. Implementing the controls by a single autonomous material apparatus is a separate question. For a classical path $\tau$, keep the same operations and use generator $\dot\tau(s)H(s)$ on the probe and its active memory. One path is drawn for the entire run. Feedback uses the observed records, and the same path continues across the interventions.

By \eqref{eq:rooterror}, replacing the square-root evolution by $A_N\otimes I+R_N\otimes H(s)$ costs at most
\begin{equation}\label{eq:curvature}
        \kappa_N(T,h)=\frac{Th^2 b_+^2}
               {N(a_-^2-2hb_+/N)^{3/2}}
\end{equation}
in output trace norm whenever the denominator is positive. Duhamel's inequality on the intervals adds their lengths, and common pulses preserve the norm. Passing to the interaction picture gives the generator $R_N(s)\otimes H(s)$.

\begin{theorem}[A single law for all controlled protocols]\label{thm:path}
Choose $0<l<r_-\le r_+<u$. For each $N,T>0$ and environment preparation $\rho_N$ there is a probability law on $C^1$ paths with $\tau(0)=0$ and $l\le\dot\tau\le u$, independent of the protocol and the probe energy bound. For every allowed $h$ the worst output trace-norm error relative to this law is at most
\begin{equation}\label{eq:patherror}
 \min\left\{2,\ \kappa_N(T,h)
       +C_{l,u}(hT(1+T)+h^2T^2)\frac{(1+T)^d}{N}\right\}.
\end{equation}
The constant may depend on the uniform local bounds and $d$. In particular the error is $O_{T,h}(N^{-1})$ on fixed windows and tends to zero for fixed $h$ and $T=o(N^{1/(d+2)})$. The order $N^{-1}$ on a fixed positive window cannot in general be improved. Theorem~\ref{thm:duration} below shows why this growing-window exponent is also sharp in the stated class.
\end{theorem}

\subsection{Locality estimates}

\begin{lemma}\label{lem:locality}
Write $\epsilon=(1+T)^d/N$. For each $F,G_1,G_2$ chosen from $R_N(s)$ and its first two derivatives at arbitrary times in $[0,T]$,
\begin{equation}\label{eq:nested}
 \|F\|\le C,\quad \|[F,G_1]\|\le C\epsilon,\quad
             \|[G_2,[G_1,F]]\|\le C\epsilon^2 .
\end{equation}
In particular the bound for $\dot R_N$ is independent of $T$.
\end{lemma}
\begin{proof}
Write $b_N(s)$ for the free evolution of $b_N$. At time zero its first two derivatives are averages of bounded finite-range terms, by counting the interactions intersecting a fixed support and then its fixed enlargement. The Lieb--Robinson bound \cite{nachtergaelesims} allows each evolved local term to be expanded in shells of radius $c+vT+j$ and norm at most $C e^{-\gamma j}$, $j\ge0$. Indeed average over unitaries on the exterior sites to project onto each ball algebra. The discarded norm is bounded by summing the single-site commutator bound outside the ball, absorbing polynomial volume factors by increasing $v$ and decreasing $\gamma$. Take successive differences and keep the initial ball as shell zero. The construction works on periodic boxes with their periodic metric.

For $a_N,b_N(s)$ and the indicated derivatives, the first commutator now counts intersecting supports. A double commutator requires a connected triple of supports. With radii fixed by $j_1,j_2,j_3$, the counts are at most $CN(1+T+\sum j_i)^d$ and $CN(1+T+\sum j_i)^{2d}$, respectively. The normalizations and the summable shell factors give \eqref{eq:nested}.

Each remaining operator $S$ solves $\{a_N,S\}=2B$ with $B$ one of these averages. Commuting once gives
\[
   \|[X,S]\|\le a_-^{-1}
        (\|[X,B]\|+\|S\|\,\|[X,a_N]\|).
\]
For a double commutator, abbreviating $a_N$ by $a$,
\begin{align*}
 \{a,[X,[Y,S]]\}
 &=2[X,[Y,B]]-\{[X,[Y,a]],S\}\\
 &\quad-\{[Y,a],[X,S]\}-\{[X,a],[Y,S]\}.
\end{align*}
Invert the Sylvester map and induct on the number of solution operators in the commutator. The Jacobi identity puts a chosen solution in the inner bracket if necessary. The final two products are controlled by the first commutator estimates. This proves the lemma.
\end{proof}

\subsection{Constructing the path}

\begin{proof}[Proof of Theorem~\ref{thm:path}]
Set $m=\max(1,\lceil T\rceil)$ and $\sigma^2=m\epsilon$. If $\sigma\ge1$, any fixed rate in $[r_-,r_+]$ gives an $O(hT)$ comparison by Duhamel for the linear model, sufficient after adjusting the constant. Suppose $\sigma<1$.

\paragraph{A multiscale expansion.}
Interpolate $R_N(s)$ linearly on $m$ equal intervals. The initial coefficients $D_i$ are its nodal values with weights $w_i=1$. Bisect repeatedly. On an interval at refinement level $j\ge0$ add the midpoint correction
\[
 D_i=R_N(s_{\rm mid})-\tfrac12(R_N(s_{\rm left})+R_N(s_{\rm right})),
                  \qquad w_i=4^{-j},
\]
times the piecewise linear hat of height one supported on that interval. The correction is an integral of $\ddot R_N$ with a kernel of $L^1$ norm at most $C w_i$. By Lemma~\ref{lem:locality},
\begin{align}
 \|D_i\|&\le Cw_i,\quad
 \|[D_i,D_k]\|\le C\epsilon w_iw_k,\notag\\
 \|[D_k,[D_k,D_i]]\|&\le C\epsilon^2 w_iw_k^2 .
 \label{eq:coeffbounds}
\end{align}
Stop after sufficiently many levels that the uniform interpolation error is at most $C\epsilon$. Write the interpolant as $\sum_i c_i(s)D_i$. Each level has at most $m2^j$ corrections and at most one active hat at any $s$, in addition to two possible initial hats. Hence
\begin{equation}\label{eq:sums}
            \sum_i w_i^{3/2}\le Cm,\qquad
            \sup_s\sum_i |c_i(s)|w_i^{1/4}\le C .
\end{equation}

\paragraph{Simultaneous scalar readings.}
For every coefficient in a fixed order introduce a fresh pointer by the isometry
\[
 (W_i\psi)(y_i)=(2\pi\sigma_i^2)^{-1/4}
       \exp(-(y_i-D_i)^2/(4\sigma_i^2))\psi,\qquad
                    \sigma_i=\sigma w_i^{1/4}.
\]
Let $J$ be their successive composition and $Y_i$ multiplication by $y_i$ on the enlarged space. These isometries are used to construct a probability law. They require no intervention on the physical environment.

The compression $\mathcal M_i(X)=W_i^*(X\otimes I)W_i$ multiplies each block in the $D_i$ basis by $\exp(-(\lambda-\lambda')^2/(8\sigma_i^2))$. Thus it is the average of conjugation by $e^{\ii zD_i}$ for a centered real Gaussian $z$ of variance $1/(4\sigma_i^2)$. Taylor's formula gives
\[
 \|\mathcal M_i(X)-X\|\le
    (8\sigma_i^2)^{-1}\|[D_i,[D_i,X]]\|.
\]
Put $\mathcal P_i=\mathcal M_1\cdots\mathcal M_{i-1}$. Integration of the pointer moments yields
\[
 J^*Y_iJ=\mathcal P_i(D_i),\qquad
 J^*Y_i^2J=\mathcal P_i(D_i^2)+\sigma_i^2 I.
\]
For any consecutive subproduct $L$ of the isometries, telescope the compressions by contractivity. For $D_i^2$ use the double commutator product rule with extra term $2[D_j,D_i]^2$. Since $\epsilon^2m/\sigma^2=\epsilon$, \eqref{eq:coeffbounds} and \eqref{eq:sums} give
\begin{align}
 \|L^*D_i^p L-D_i^p\|&\le C w_i^p\epsilon \quad (p=1,2),\notag\\
 \|D_i L-LD_i\|&\le C w_i\sqrt\epsilon .\label{eq:subproduct}
\end{align}
Here $D_i$ always acts on the remaining environment. The second bound follows by expanding the squared norm. The pointer moment identities similarly give
$\|Y_iJ-JD_i\|\le C\sigma w_i^{1/4}$.
For $Y(s)=\sum_i c_i(s)Y_i$ summation and interpolation therefore yield
\begin{equation}\label{eq:compression}
 \|Y(s)J-JR_N(s)\|\le C\sigma,\qquad
 \|J^*Y(s)J-R_N(s)\|\le C\epsilon .
\end{equation}

\paragraph{Positive rates.}
Choose a smooth real $f$ equal to the identity on a neighborhood of $[r_-,r_+]$, taking values in $[l,u]$ and constant outside a compact set. Write $Y=Y(s)$ and $D=R_N(s)$. Then
\begin{equation}\label{eq:tail}
       \|J^*|f(Y)-Y|J\|\le C_{l,u}\sigma^2 .
\end{equation}
Indeed, dominate $|f(y)-y|$ by a constant times $(1+y^2)(1-\zeta(y))$ for a smooth compactly supported $0\le\zeta\le1$ equal to one on the spectral interval and supported where $f(y)=y$. Compression of $Y^2$ differs from $D^2$ by $O(\sigma^2)$, by expanding $YJ=JD+(YJ-JD)$ and using both estimates in \eqref{eq:compression}. For the compactly supported part use Fourier inversion and
\begin{align*}
 \|e^{\ii vY}J-Je^{\ii vD}\|&\le C|v|\sigma,\\
 \|J^*e^{\ii vY}J-e^{\ii vD}\|&\le C(|v|\epsilon+v^2\sigma^2).
\end{align*}
The first estimate is Duhamel's formula on the range of $J$, where $YJ$ is bounded. In the compressed integral replace $J^*e^{\ii(v-w)Y}$ by $e^{\ii(v-w)D}J^*$ and bound the error by the first estimate. This proves the second. The dominating function vanishes at $D$, which proves \eqref{eq:tail}.

Push the joint pointer law in $J\rho_NJ^*$ forward by
\[
                \tau_y(t)=\int_0^t f\left(\sum_i c_i(s)y_i\right)\dd s .
\]
The integrand is continuous with values in $[l,u]$. This completes the construction of the common law.

\paragraph{Why the pointer noise does not accumulate coherently.}
A direct comparison of the two evolving vectors would charge the full pointer width at each time. We instead compare observables and integrate once by parts in each pointer. Let $U$ be the interaction-picture propagator with $R_N(s)$ and $V$ the one with $f(Y(s))$, both with the same dilated pulses. For each subinterval $[s,t]$ and probe-memory self-adjoint contraction $O$ put
\[
       Q=V(t,s)^*OV(t,s),\qquad
       M=\sup_{s,t,O}\|J^*QJ-U(t,s)^*OU(t,s)\|\le 2.
\]
Identities on unobserved spaces are implicit. The operator $Q$ is multiplication by a matrix on the probe and memory, independent of the residual environment. In particular $[Q,D_i]=0$. Duhamel differentiation at fixed pointer values gives
\[
 \|\partial_i Q\|\le 2h\|f'\|_\infty\int_s^t |c_i(v)|\,\dd v
                  \le C h\min(1,T),
\]
since each hat is supported on an interval of length at most two. The definition of $M$ for $O$ and $O^2$ gives
\begin{equation}\label{eq:leak}
 \|(I-JJ^*)QJ\|^2
       =\|J^*Q^2J-(J^*QJ)^2\|\le3M .
\end{equation}

Factor $J=L_iW_iK_i$ in time order of the pointer construction, so $K_i$ precedes and $L_i$ follows the $i$th pointer. Define
\begin{align*}
 E_i&=L_i(Y_i-D_i)W_iK_i=-2\sigma_i^2\partial_iJ,\\
 B_i&=L_iW_i(D_iK_i-K_iD_i),\qquad
 F_i=(L_iD_i-D_iL_i)W_iK_i .
\end{align*}
Here $\partial_i$ differentiates the wave function with respect to $y_i$. Thus $Y_iJ-JD_i=E_i+B_i$ and $(Y_i-D_i)J=E_i+F_i$. For $Z_i=B_i$ or $F_i$, \eqref{eq:subproduct} gives
\[
      \|Z_i\|\le Cw_i\sqrt\epsilon,\qquad
      \|J^*Z_i\|\le Cw_i\epsilon .
\]
For example $J^*F_i$ is the compression of $D_i-L_i^*D_iL_i$ by $W_iK_i$. Resolve the identity into $JJ^*$ and its complement and apply \eqref{eq:leak} to obtain
\begin{equation}\label{eq:QZ}
       \|J^*Q Z_i\|\le Cw_i(\epsilon+\sqrt{\epsilon M}) .
\end{equation}
The Gaussian tails justify integration by parts, giving
\[
 J^*QE_i+E_i^*QJ=2\sigma_i^2J^*(\partial_i Q)J .
\]
Also $J^*Q(E_i+F_i)$ is self-adjoint since $Q$ commutes with $Y_i-D_i$. Combining the symmetric and skew parts gives the exact identity
\begin{equation}\label{eq:byParts}
 J^*QE_i=\sigma_i^2J^*(\partial_iQ)J+
                    \tfrac12(F_i^*QJ-J^*QF_i).
\end{equation}
Consequently, summing with the coefficients $c_i(s)$, using \eqref{eq:sums} and paying the interpolation error, we find
\[
 \|J^*Q(Y(s)J-JR_N(s))\|
   \le C\big(h\min(1,T)\sigma^2+\epsilon+\sqrt{\epsilon M}\big).
\]
Replacing $Y$ by $f(Y)$ costs at most $C_{l,u}\sigma^2$, by \eqref{eq:tail} and the operator inequalities $-|f(Y)-Y|\le Q(f(Y)-Y)\le |f(Y)-Y|$.

\paragraph{Closing the estimate.}
On an interval $[a,t]$ compare the output observables by differentiation. Writing $Q=V(t,s)^*OV(t,s)$, we obtain
\begin{align*}
 \partial_s\big(U(s,a)^*J^*QJU(s,a)\big)
     &=\ii U(s,a)^*(C_s-C_s^*)U(s,a),\\
 C_s&=J^*Q(f(Y(s))J-JR_N(s))(I\otimes H(s)).
\end{align*}
This follows by expanding the two commutators and moving $H(s)$ through $J$ on the appropriate side. No commutation of $Q$ with $H(s)$ is used. The derivative is bounded by $2\|C_s\|$. The multipliers are bounded and strongly continuous between interventions. Common pulses cancel from the comparison. Integration and the supremum give
\[
 M\le C_{l,u}hT\big((1+h\min(1,T))\sigma^2+\sqrt{\epsilon M}\big).
\]
Absorb the square root by Young's inequality. Since $\sigma^2=m\epsilon$ and $m\min(1,T)\le 2T$, this gives
$M\le C_{l,u}(hT(1+T)+h^2T^2)\epsilon$.
The diagonal pointer evolution implements the path average on tracing out the unobserved systems. Duality and \eqref{eq:curvature} prove \eqref{eq:patherror}.

\paragraph{Optimal order at fixed time.}
Let $a_N=aI$ and $b_N=bI$ with $a,b>0$. At probe energies $0,q,2q$ the second difference of $K_N(e)=\sqrt{N^2a^2+2Nbe}$ is $-b^2 q^2/(Na^3)+O(N^{-2})$. At $T>0$ the distance \eqref{eq:three} is therefore $Tb^2q^2/(2Na^3)+O(N^{-2})$. Any path law supplies a one-time law at $T$. Taking a fixed $0<2q\le h$ proves optimality for positive $h$.
\end{proof}

\begin{remark}
The path law need not converge along the entire sequence of arbitrary preparations. Its supports on fixed windows are equi-Lipschitz, so subsequences converge weakly in the uniform topology. Every limit has slopes between $r_-$ and $r_+$ in the increment sense. Indeed multiplication by a bounded continuous function of $f(Y(s))$ that vanishes on $[r_-,r_+]$ has compression tending uniformly to zero by the following argument. The Fourier estimate above gives $\|f(Y(s))J-JR_N(s)\|=O(\sigma)$. Approximate the continuous function by polynomials on the compact interval $[l,u]$ and use this last estimate for each power. Apply this to the distance to $[r_-,r_+]$ and integrate in $s$. The expected violation of either increment bound tends to zero. Fixed piecewise constant protocols depend continuously on the increments, so every such limit is operational. The small slack in $l,u$ permits a smooth cutoff at finite $N$.

If the outputs converge for all fixed protocols, there is at most one possible limiting path law. On a partition use a two-level probe with energies $\pm\lambda_j/2$ in interval $j$ and no intermediate pulse. Its coherence gives the joint characteristic function of the increments at $(\lambda_j)_j$. Even a fixed positive energy bound gives an open neighborhood of the origin, sufficient by compact support. This determines all finite-dimensional distributions and hence the law on continuous paths.
\end{remark}

\subsection{Sharpness of the growing time window}\label{sec:lower}

The scalar example detects curvature. We now show that even a linearized clock can fail to have any common path on the scale $N^{1/(d+2)}$. The mechanism is a pair of incompatible macroscopic readings. We realize them with a time-independent, finite-range reference Hamiltonian. The construction uses gate propagation along a path \cite{Caha,Nagaj} and the engineered couplings of perfect state transfer \cite{Christandl}.

\begin{theorem}[Sharp duration for unrestricted local preparations]\label{thm:duration}
For every integer $d\ge1$ and $h>0$ there exist a sequence satisfying \eqref{eq:local}, product preparations across disjoint cubes, and $T_N\asymp N^{1/(d+2)}$ for which a single three-level probe switched on in two intervals stays a positive distance from every common classical path model. This holds both for the affine approximation and for the full positive square root. The same fixed probe input works against all candidate laws along the sequence at all sufficiently large volumes.
\end{theorem}

\begin{proof}
We first specify two logical measurements, then realize them using local interactions.
Take $L^2$ cubes of side $L$, so $N=L^{d+2}$, and omit interactions across cubes. They can tile a rectangular box, or a cube by taking $L$ a $d$th power. Each site carries a data spin and a bounded number of extra spins described below. In each cube encode one logical spin by the two aligned words $|0\cdots0\rangle,|1\cdots1\rangle$. Let $\mathcal J$ embed all logical spins with the extra spins initialized. Put
\[
 m_Z=N^{-1}\sum_x Z_x,\quad
 \overline P=L^{-2}\sum_{\nu=1}^{L^2}P_\nu\quad(P=Z,X)
\]
where $Z_x$ acts on data and $P_\nu$ on logical spins. We will construct a sum $Q_N$ of bounded local interactions and $T=\pi M/2$, $w=\alpha M$, where $M\asymp L$ and $\alpha>0$ is fixed and small, such that for $m_Z(s)=e^{\ii sQ_N}m_Ze^{-\ii sQ_N}$,
\begin{align}
 m_Z(s)\mathcal J&=\mathcal J\overline Z+O(e^{-cL})\quad(0\le s\le w),\notag\\
 m_Z(s)\mathcal J&=\mathcal J\overline X+O(e^{-cL})\quad(T-w\le s\le T),\label{eq:logical}\\
 \|Q_N\mathcal J\|&\le C L^{d/2}.\notag
\end{align}
Errors here are operator norms on the full input code. Constants in exponential bounds may decrease to absorb polynomial factors.

\paragraph{From these observations to an obstruction.}
Set $A_N=NaI+Q_N$, with a fixed $a$ large enough for uniform positivity, and $b_N=bI+\beta m_Z$ with $b>|\beta|>0$. Turn on $H=\diag(0,q,2q)$ only in the two stated windows, with $0<2q\le h$. Replacing $R_N$ by $b_N/a$ in the affine evolution costs $o(1)$ on the encoded inputs. Indeed along the latter evolution the vector $\psi_s$ satisfies
\[
 \|(a_N-aI)\psi_s\|\le C L^{d/2}/N+
                 sh\|[a_N,b_N]\|/a\le C_h(L^{d/2}+T)/N .
\]
Use $R_N=b_Na_N^{-1}+O(N^{-1})$ and integrate the difference on $\psi_s$. The error is $O_h(T(1+L^{d/2}+T)/N)=o(1)$. The branch error \eqref{eq:curvature} also vanishes.

In the interaction picture of $A_N$, after removing the drift $2wb/a$, Duhamel and \eqref{eq:logical} reduce the probe branch of energy $e$ to a product of $L^2$ logical evolutions
\[
             U_e=e^{-\ii e\theta X}e^{-\ii e\theta Z},\qquad
             \theta=\beta w/(aL^2),
\]
with error $O_h(Te^{-cL})$. Prepare each logical spin in the $+1$ eigenstate of $Y$. The exact single-spin echo and the limiting full echo are
\begin{align*}
 \langle U_f^* U_e\rangle
   &=\cos^2((e-f)\theta)+\ii\sin((e-f)\theta)\sin((e+f)\theta),\\
 \langle U_f^* U_e\rangle^{L^2}
   &\longrightarrow\exp\big(-\lambda^2(e-f)^2+
                                  \ii\lambda^2(e^2-f^2)\big),
\end{align*}
where $\lambda=\lim L\theta\ne0$ by the choice of $M$ below. A scalar path contributes only the sum of its two active increments. It must give equal adjacent coherences, and removing the drift preserves this restriction. Theorem~\ref{thm:three} gives the limiting lower bound
\[
                e^{-\lambda^2 q^2}|\sin(\lambda^2q^2)|>0
\]
for sufficiently small fixed $q>0$. The fixed input of Theorem~\ref{thm:three} attains this lower bound in the limit. After drift correction one may also keep its observable fixed by using the phase of the limiting difference.

\paragraph{Implementing the two observations.}
It remains to verify \eqref{eq:logical} without any external gate pulses on the reference. In a cube decode the repetition code to one root spin, apply a Hadamard there, and re-encode. The resulting unitary conjugates the logical $Z$ to $X$. The decoding takes $d$ stages. In stage $k$ use all lines parallel to axis $k$ with coordinates $1,\ldots,k-1$ fixed at their first site. Along each line apply controlled flips from site $j$ to $j+1$ in order $j=L-1,\ldots,1$. An aligned line is reduced to its first bit followed by zeros. The lines within a stage are disjoint. After the root gate, reverse these stages and their gate orders. There are $K=2d+1$ stages in total.

Each line in each stage has its own moving excitation, called a cursor, with one additional cursor on a line through the root for the Hadamard. Its path $j=0,\ldots,M$, $M=(2K+3)L-1$, makes $2K+3$ traversals of the line in alternating directions, repeating the endpoint when changing direction. A local track label records the traversal. On traversal $2k$ (numbered from zero), the cursor assigned to stage $k$, $1\le k\le K$, performs its gates, one per internal edge, with initial orientation chosen to give the required order. For the Hadamard only one edge incident to the root carries a gate. Every other hop carries the identity. In the sector of one excitation per cursor its contribution to $Q_N$ is
\begin{equation}\label{eq:hop}
 \sum_{j=0}^{M-1}\frac{\sqrt{(j+1)(M-j)}}{M}
        \left(|j+1\rangle\langle j|\otimes U_j+
                       |j\rangle\langle j+1|\otimes U_j^*\right),
\end{equation}
where $U_j$ denotes that edge's data gate. On the full tensor product implement a hop by matrix units taking an occupied site and a vacant neighbor to a vacancy and the next track state, with the reverse term its adjoint. Track changes at a repeated endpoint act on one site. This preserves the specified sector. Use a separate vacancy and track register for each stage at a site, leaving unused registers idle. The stages share the data spin. Each site lies on at most one line per stage and has only a fixed number of tracks depending on $d$. Thus the local dimension, interaction radius and sum of incident interaction norms are bounded independently of $L$. Initialize each cursor at zero. For $L\ge2$ the first hop has coefficient $1/\sqrt M$ and different first hops have orthogonal outputs. With $O_d(L^{d+1})$ cursors in all, this proves the last bound of \eqref{eq:logical}.

\paragraph{Synchronization estimate.}
For free motion a cursor starting at zero has a binomial position distribution with $M$ trials and success probability $\sin^2(s/M)$. Indeed the hopping matrix is the restriction of $M^{-1}\sum_{j=1}^M X_j$ to the symmetric subspace in the basis of excitation counts. The mean position $\mu(s)=M\sin^2(s/M)$ increases from $0$ to $M$. Declare stage $k$ active for the purposes of this estimate when
\[
           (2k-1/3)L\le\mu(s)\le(2k+4/3)L .
\]
These intervals are disjoint. Outside its active interval a cursor has probability $O(e^{-cL})$ of being at either end of any of its gate edges by the binomial tail bound, since their positions lie in $[2kL,(2k+1)L-1]$.

For clarity, compare the exact vector with the following piecewise defined vector. Take freely evolving cursors and the input data after the completed stages. During the active stage dress the data, conditionally on each active cursor position $j$, by the product of that line's first $j$ gates in order. Active lines are disjoint, so these dressings commute. On a fixed piece the vector solves the equation with only the active gates retained. This follows by conjugating the free hopping by the position-dependent product, which inserts $U_j$ on the forward edge $j\to j+1$. The dressing leaves all joint position probabilities unchanged. The difference of the two generators on this vector has norm at most a polynomial in $L$ times $e^{-cL}$ by the inactive-edge bound. At a switch the jump has the same bound, since the affected cursors are before their first or beyond their last gate except on a binomial tail. These estimates hold for every normalized data vector, including entangled inputs. Duhamel on the pieces and summation over switches prove a uniform exponentially small vector error.

Choose $(2K+3)\sin^2\alpha<1/2$ with $\alpha>0$ small. The first and last windows then precede and follow all active intervals. There the comparison is free cursor motion with respectively the original data and the completed logical Hadamards. On the code $m_Z$ acts as $\overline Z$. Applying the vector estimate before and after this action proves \eqref{eq:logical}. Finally $\lambda=\beta\alpha(2K+3)/a$. This completes the construction.
\end{proof}

The duration lower bound uses inhomogeneous interactions and states entangled within growing cubes. It concerns the class in \eqref{eq:local} with arbitrary preparations. It does not impose the same time limit on a fixed homogeneous Hamiltonian, a clustered phase or a ground state.

\section{When is the limiting clock deterministic?}\label{sec:det}

\subsection{An intrinsic test using the actual preparation}

Set $X_N(t)=\int_0^t R_N(s)\,\dd s$ and let $\mu_{N,t}$ be its spectral law in $\rho_N$. Write $m_N(t)=\tr(\rho_N X_N(t))$, $v_N(t)=\Var_{\rho_N}X_N(t)$. For one constant probe the spectral law gives a more direct estimate than the common path. On $0\le t\le T$ put $c_T=N\sup_{0\le s,u\le T}\|[R_N(s),R_N(u)]\|$, bounded uniformly in $N$ for fixed $T$ by Lemma~\ref{lem:locality}. Then
\begin{equation}\label{eq:onetime}
 \left\|\Phi^{H}_{N,t}-\int\U_\tau^H\,\dd\mu_{N,t}(\tau)\right\|_\diamond
  \le \eta_N(t,h):=\kappa_N(t,h)+c_T h^2 t^2/(2N).
\end{equation}
Indeed the generator of $\exp(-\ii X_N(t)\otimes H)$ is the average of $R_N(t)\otimes H$ conjugated by $\exp(-\ii s X_N(t)\otimes H)$ for $0\le s\le1$. Its difference from $R_N(t)\otimes H$ has norm at most $h^2 c_T t/(2N)$. Integrating and doubling for the output proves \eqref{eq:onetime}.

Taylor expansion at the mean of a classical conjugation, with generator of diamond norm at most $2h$, gives
\begin{equation}\label{eq:upper}
 \|\Phi^H_{N,t}-\U^H_{m_N(t)}\|_\diamond\le\eta_N(t,h)+2h^2v_N(t).
\end{equation}
Conversely choose $H=\diag(\omega/2,-\omega/2)$ with $\omega\ne0$ and $|\omega|(r_+-r_-)T\le\pi$. For every $z\in\R$,
\begin{equation}\label{eq:lower}
 \|\Phi^H_{N,t}-\U^H_z\|_\diamond
        \ge 2\omega^2 v_N(t)/\pi^2-\eta_N(t,|\omega|/2).
\end{equation}
For independent $Y,Y'$ of law $\mu_{N,t}$,
$1-|\E e^{-\ii\omega Y}|^2=\E(1-\cos(\omega(Y-Y')))\ge4\omega^2v_N(t)/\pi^2$.
Use a balanced superposition and $1-|z'|\ge(1-|z'|^2)/2$ for $|z'|\le1$.

\begin{theorem}[Concentration without stationarity]\label{thm:concentration}
For $0\le s\le T$ with $T>0$ fixed, set
\[
 r_N^0(s)=\frac{\tr(\rho_N b_N(s))}{\tr(\rho_N a_N)},\qquad
 d_N(s)=b_N(s)-r_N^0(s)a_N .
\]
The following are equivalent as $N\to\infty$.
\begin{enumerate}
\item At every rational $t\in[0,T]$, the distance to the closest deterministic phase tends to zero for the single two-level gap chosen in \eqref{eq:lower}.
\item $\sup_{0\le t\le T} v_N(t)\to0$.
\item $\sup_{0\le s\le T}\|d_N(s)\|_{\rho_N}\to0$.
\item For every fixed energy bound, all protocols of Theorem~\ref{thm:path} are uniformly approximated by the deterministic path $m_N(t)$.
\end{enumerate}
One can also use $\int_0^t r_N^0(s)\,\dd s$ in the last condition. Convergence to one fixed path requires convergence of the calibration in addition.
\end{theorem}
\begin{proof}
The lower bound and equicontinuity of $v_N$ give the first implication. Centering is an orthogonal projection in the state seminorm after quotienting its null space. Using forward or backward differences of $X_N$, with $0<\delta<T/2$, gives
\[
 \sup_s\sqrt{\Var_{\rho_N}R_N(s)}
 \le 2\delta^{-1}\sup_t\sqrt{v_N(t)}+
                \tfrac12\delta\sup_s\|\dot R_N(s)\| .
\]
Thus the rate variance vanishes uniformly by taking limits in this order. The Sylvester identity gives $\tr(\rho_N b_N(s))=\Re\tr(\rho_N a_NR_N(s))$. Consequently
\[
 \left|\tr(\rho_N R_N(s))-r_N^0(s)\right|
       \le(a_+/a_-)\sqrt{\Var_{\rho_N}R_N(s)} .
\]
Also $R_N(s)=a_N^{-1}b_N(s)+\tfrac12a_N^{-1}[a_N,R_N(s)]$, where the commutator is $O(N^{-1})$ uniformly in time by free evolution. Thus
\begin{equation}\label{eq:relative}
 a_+^{-1}\|d_N(s)\|_{\rho_N}-C/N\le\|R_N(s)-r_N^0(s)I\|_{\rho_N}
    \le a_-^{-1}\|d_N(s)\|_{\rho_N}+C/N.
\end{equation}
This proves the third condition. Conversely compare the interaction with a scalar path of rate $r(s)$ on a purified initial state. The scalar evolution keeps the reference factor unchanged. Duhamel bounds the output error by
\[
             \kappa_N(T,h)+2h\int_0^T\|R_N(s)-r(s)I\|_{\rho_N}\,\dd s .
\]
Take $r=r_N^0$ or the mean rate, which minimizes the integrand. This proves the fourth condition and the first follows by restriction. The two calibrations converge to each other uniformly. Bounded positive slopes give compactness, and different limiting paths are distinguished by some gap.
\end{proof}

\subsection{Correlations and calibrations}

For stationary $\rho_N$ condition 3 need only be checked at zero. Suppose in boxes of side $L$, $N=L^d$, the connected two-point functions of $d_x=b_x-r_N^0(0)a_x$ have absolute value bounded by $C(1+|x-y|)^{-p}$ for $p>0$. Summing in shells and using \eqref{eq:relative} gives
\[
 \|R_N-r_N^0(0)I\|_{\rho_N}^2=O(f_p(L)),\qquad
 f_p(L)=
 \begin{cases}
 L^{-p},&0<p<d,\\
 L^{-d}\log(2+L),&p=d,\\
 L^{-d},&p>d .
 \end{cases}
\]
The controlled estimate of Theorem~\ref{thm:variance} therefore bounds the mean-path output error by $O_h(t/N+t^2 f_p(L))$. Hence deterministic comparison is uniform up to $t=o(f_p(L)^{-1/2})$ by this estimate. Exponential clustering in a uniformly gapped unique ground state is one sufficient mechanism \cite{nachtergaelesims,hastingskoma}. The relevant fluctuation is the difference of the densities. For instance $b_N=r a_N$ gives $R_N=rI$ even with macroscopic variance of each density.

\begin{example}[Two distinct obstructions]
With $a_N=aI$, $b_N=bI+\beta N^{-1}\sum_j Z_j$ and the tracial product preparation, $b>|\beta|>0$, the calibrated affine coherence at gap $\omega$ is $\cos(\omega\beta t/(aN))^N$. At $t=s\sqrt N$ its limit is $\exp(-\omega^2\beta^2 s^2/(2a^2))$. Equation \eqref{eq:curvature} gives the same limit for the quadratic clock. The $\sqrt N$ crossover can therefore occur even in a product state.

Alternatively take $A_N=NaI+J\sum_{j=1}^{N-1}(I-Z_jZ_{j+1})/2$ with $J>0$ and the same $b_N$. In an equal superposition or equal mixture of the two aligned ground states the limiting rate is $(b\pm\beta)/a$ with equal probabilities. The excitation gap above this two-dimensional space does not enforce a deterministic time.
\end{example}

\subsection{Which distribution is selected by a state?}

For the next statement consider increasing cubes with $N$ sites and homogeneous finite-range densities $a,b$. Allow boundary modifications of uniformly bounded local strength in a layer of fixed width. The infinite-volume dynamics generated by the interaction of $a$ is denoted by $\alpha^s$. Take the finite preparations to be the restrictions of one translation-invariant spin state
$\omega=\int\omega_\xi\,\dd\pi(\xi)$ decomposed into spatially ergodic states.

\begin{theorem}[Phase distribution]\label{thm:phase}
On each fixed window and at each fixed energy bound, the outputs converge uniformly over the protocols of Theorem~\ref{thm:path} to those of the following common clock. Draw $\xi$ once with law $\pi$ and use
\begin{equation}\label{eq:phase}
             \tau_\xi(t)=\int_0^t
       \frac{\omega_\xi(\alpha^s(b))}{\omega_\xi(a)}\,\dd s .
\end{equation}
This clock is deterministic precisely when these paths agree almost surely. If the mixture $\omega$ is stationary under $\alpha^s$, this is equivalent to absence of a zero-momentum atom in the spatial spectral measure of $b-ra$ in $\omega$, where $r=\omega(b)/\omega(a)$.
\end{theorem}
\begin{proof}
In the representation of each ergodic component, spatial means of a local observable converge strongly to its scalar expectation. Indeed the mean ergodic theorem gives convergence on the cyclic vector. Commutators with each fixed local observable tend to zero in norm by support counting. Hence the limit extends by uniform boundedness to a central operator, also invariant under translations. Its spectral projections would split the state into invariant states if it were nonscalar. This proves the assertion by extremality. Norm approximation extends it to quasi-local observables.

For fixed $T$, the finite-volume evolution of $b_N$ differs in norm by $o(1)$ from the spatial mean of $\alpha^s(b)$, uniformly for $0\le s\le T$. To see this, omit sites in a boundary strip of width $L$, apply the finite-range propagation bound in the interior, then send the volume and afterwards $L$ to infinity. Boundary terms in the averages vanish in norm. Uniformity of strong convergence in $s$ follows by a finite time net and norm continuity. Thus on the component cyclic vector $a_N$ tends to $\omega_\xi(a)$ and $b_N(s)$ to $\omega_\xi(\alpha^s(b))$, in the sense of vanishing norm of their centered vectors. In particular the two limits obey the bounds in \eqref{eq:local}.

The estimate \eqref{eq:relative} for the rate difference works with any scalar rate substituted on both sides. With $\dot\tau_\xi$ it gives vanishing error in the component state seminorm. The last Duhamel comparison in Theorem~\ref{thm:concentration} is uniform over all protocols. Integrate its bound by dominated convergence. For necessity of a single path, use one sufficiently small gap at rational times. Equality in the modulus bound for its characteristic function forces the phase to be constant almost surely. The small gap removes wrapping. Continuity then gives agreement on the whole window.

Suppose now that $\omega$ is stationary. The mass at zero momentum of a local observable $D$ is the squared norm of the invariant projection of its cyclic vector, equivalently the limit of the mean-square spatial averages. Thus it equals $\int|\omega_\xi(D)|^2\,\dd\pi(\xi)$, also for quasi-local $D$ by approximation. Stationarity and translation covariance make this mass the same for $d_0=b-ra$ and $\alpha^s(d_0)$. Moreover $\omega_\xi(\alpha^s(a))=\omega_\xi(a)$ by the boundary comparison above applied to the conserved average $a_N$. Therefore zero mass gives the same slope $r$ almost surely at each rational $s$, and then at every $s$ by continuity. Conversely, equality of the paths gives a common slope at zero, necessarily $r$ by averaging. This makes the zero-mode mass vanish.
\end{proof}

Stationarity of a mixture should not silently be applied to its individual spatial components. Also, convergence on every fixed local observable alone need not determine the clock. On even rings, compare the equal mixture of the two aligned configurations with a uniformly translated configuration of two oppositely aligned half-rings. Their local limits agree. For $a_N=aI$ and $b_N=bI+\beta N^{-1}\sum_jZ_j$ the first has two rates and the second has only $b/a$. The probability of seeing an interface in any fixed block tends to zero.

\section{Ground-state clocks on growing windows}\label{sec:ground}

Suppose $\rho_N$ is supported in the lowest eigenspace of $A_N$, of energy $E_{0,N}=Na_{0,N}$. Degeneracy is allowed. The static model draws the rate from the spectral distribution of $b_N/a_{0,N}$ in $\rho_N$ and keeps it fixed across all interventions. This uses the ground energy of $A_N$, not the ground energy of a coupled probe.

\begin{theorem}[Comparison with a static rate]\label{thm:freeze}
For fixed $h$, sufficiently large $N$ and any $t\ge0$, the worst output trace-norm error of this static model in the protocols of Theorem~\ref{thm:path} is bounded by
\begin{equation}\label{eq:freeze}
 \min\left\{2,\ \kappa_N(t,h)+\frac{2D_* h^2 t^3}{3N}
                   +C_h\frac{t^2+t^3}{N^2}\right\}.
\end{equation}
Here $D_*$ is any uniform constant with $\|[R_N,[A_N,R_N]]\|\le D_*/N$, which exists under \eqref{eq:local}. No gap is needed. In particular the comparison is uniform for $t=o(N^{1/3})$.
\end{theorem}
\begin{proof}
The double commutator bound follows from the equal-time estimate of Lemma~\ref{lem:locality} with $T=1$ for $R_N$ and $\dot R_N(0)$. Pay the curvature error \eqref{eq:curvature} and drop the scalar ground energy. Suppress identity factors and put
\[
 D=A_N-E_{0,N}I,\qquad V(s)=R_N\otimes H(s),\qquad
       d_*=D_*h^2/N,\qquad c_*=\sqrt{d_*/2}.
\]
Then $D\ge0$ and $\|[V(s),[V(s),D]]\|\le d_*$. For each unit $\psi$, nonnegativity of $\langle e^{\ii z V(s)}D e^{-\ii zV(s)}\rangle_\psi$ on the real line, with second derivative bounded by $d_*$ in modulus, gives
\[
        |\langle\ii[V(s),D]\rangle_\psi|^2
                 \le 2d_* \langle D\rangle_\psi .
\]
Indeed the quadratic Taylor upper bound must be nonnegative. Consequently under either $D+V(s)$ or $V(s)$, forward or backward, the energy seminorm $\|D^{1/2}\psi\|$ can increase by at most $c_*\,\Delta s\,\|\psi\|$ in elapsed time $\Delta s$. One can differentiate the square root after adding a positive regularizer and then take it to zero. Probe pulses preserve the seminorm.

Let $\chi_s$ evolve from a purified ground input under $D+V(s)$, and write $W(t,s)$ for the evolution under $V$ alone with the same pulses. For a self-adjoint contraction $O$ on the observed systems set $Q_s=W(t,s)^*OW(t,s)$. The quantity $\langle\chi_s,Q_s\chi_s\rangle$ is continuous across pulses and has derivative $\ii\langle\chi_s,[D,Q_s]\chi_s\rangle$ between them. Since $O$ commutes with $D$, applying the energy estimate first to $W$, then to $W^*$ gives
\[
       \|D^{1/2}\chi_s\|\le c_*s,\qquad
       \|D^{1/2}Q_s\chi_s\|\le c_*(s+2(t-s)).
\]
Cauchy--Schwarz bounds the derivative by $2c_*^2s(2t-s)$. Its integral is $2d_*t^3/3$. Duality proves the stated dynamic error for the reduced output.

It remains to replace the static operator $R_N$ by $S=b_N/a_{0,N}$. The Sylvester equation gives the exact identity
\[
          R_N-S=-\frac{DR_N+R_ND}{2Na_{0,N}} .
\]
The preceding energy estimate also applies to $S\otimes H(s)$ since
$\|[S,[D,S]]\|=O(1/N)$ by local support counting. Moreover
\[
 \|D^{1/2}R_N\xi\|\le C\left(\|D^{1/2}\xi\|+N^{-1/2}\|\xi\|\right).
\]
Indeed express $R_N$ by Fourier inversion of a smooth compactly supported function equal to the identity on $[r_-,r_+]$, and apply the energy estimate under $e^{\ii z R_N}$, with growth at most $C|z|/\sqrt N$ on unit vectors.

Repeat the observable comparison with forward generator $R_N\otimes H(s)$ and backward generator $S\otimes H(s)$. Both the forward vector and its image under the transported observable have norm at most one and energy seminorm at most $C_h t/\sqrt N$. The derivative is twice an imaginary part, up to sign, of a matrix element of $(R_N-S)\otimes H(s)$ between these vectors. Move $D^{1/2}$ to each side in the anticommutator identity and use the preceding estimate, noting that $H(s)$ acts only on the probe. This bounds the derivative by $C_h(t^2+t)/N^2$, giving the last term in \eqref{eq:freeze}. For $S$ alone the spectral theorem gives the asserted single draw even with noncommuting probe controls. For later use, the same switching bound holds with $D$ added to both generators.
\end{proof}

\paragraph{A noncommuting example with a product ground state.}
There is also a fixed-window $N^{-1}$ obstruction for the affine clock alone. For $T$ bounded below by a positive constant, take
\[
 A_N=Na_0 I+\frac{\pi}{T}\sum_j(I+Z_j),\qquad
 b_N=bI+\frac{\beta}{N}\sum_j X_j,\qquad b>|\beta|>0
\]
with $a_0>0$ and all spins down. Use the last comparison above with the common $D$ retained. At energy $e$, remove the classical drift and put $x_e=e\beta T/(Na_0)$. The single-spin propagator for the resulting comparison at time $T$ is $-\exp[-\ii(\pi Z+x_e X)]$. Applied to the down state it gives a down amplitude $\exp(\ii x_e^2/(2\pi))+O(x_e^4)$ and an up amplitude $O(|x_e|^3)$ by the Pauli formula. Hence the calibrated affine echo for bounded energies and $T=O(\sqrt N)$ equals
\[
 \exp\left(\frac{\ii(e^2-f^2)\beta^2T^2}{2\pi Na_0^2}\right)
        +O_h\left(\frac{T^4}{N^3}+\frac{T^2+T^3}{N^2}\right).
\]
Here the product error follows by taking the $N$th power of the single-spin inner product. At $0,q,2q$ and fixed $T$ the distance in \eqref{eq:three} is asymptotic to $q^2\beta^2T^2/(2\pi Na_0^2)$. For $T=\sqrt N$ it approaches $|\sin(q^2\beta^2/(2\pi a_0^2))|$, also for the full branch by \eqref{eq:curvature}. In the latter family the gap closes with $N$. This example distinguishes loss of a common law from loss of determinism alone.

\begin{corollary}[Transfer of fluctuations]\label{cor:transfer}
Write $\bar b_N=\tr(\rho_N b_N)$, $s_N^2=\Var_{\rho_N} b_N$ and assume $s_N\to0$, $Ns_N^3\to\infty$, $a_{0,N}\to a_0$. Suppose the spectral laws of $(b_N-\bar b_N I)/s_N$ converge weakly to the law of $Y$. At $t=u/s_N$ with $u$ in a bounded positive interval, the output is approximated with vanishing uniform error by the single random rate
\[
                \bar b_N/a_{0,N}+s_NY/a_0 .
\]
For constant $H$, after removing the deterministic rotation this gives the channel $\E\U^H_{uY/a_0}$ in diamond norm.
\end{corollary}
\begin{proof}
The bound \eqref{eq:freeze} tends uniformly to zero. The normalized variables have second moment one and hence uniformly integrable absolute values. Weak convergence therefore gives convergence in the first Wasserstein distance. Couple the normalized finite variable $Y_N$ to $Y$ with $\E|Y_N-Y|\to0$. Duhamel bounds the remaining error by $2hu\,\E|Y_N/a_{0,N}-Y/a_0|$.
\end{proof}

The limiting variable describes a centered correction. If a positive approximating rate is required one may clip to $[r_-,r_+]$ in this coupling, since the true static rate lies there. With noncommuting interventions the known drift must be tracked throughout the run. Removing one final rotation generally does not undo it.

\section{The critical Ising clock}\label{sec:ising}

Take an even ring of $N\ge4$ spins, with Pauli matrices $X_j,Y_j,Z_j$ and
\begin{equation}\label{eq:ising}
 A_N=cNI-\sum_{j=0}^{N-1}(X_j+Z_j Z_{j+1}),\qquad
 b_N=bI+\frac{\beta}{N}\sum_{j=0}^{N-1}Z_j,\qquad c>2,\quad b>|\beta|>0 .
\end{equation}
Use the unique ground state, and let $W_N$ denote the spectral variable of $N^{-7/8}\sum_j Z_j$. Write $a_0=c-4/\pi$ and define
\[
 d(x)=|\sin(\pi x)|/\pi,\quad
 \log\mathcal A=-\frac{1+\gamma}{4}
     +\sum_{j=1}^\infty\left[j\log(1-1/(4j^2))+\frac1{4j}\right],
\]
where $\gamma$ is Euler's constant. The following moments fix the normalization of the critical distribution of \cite{lamacraftfendley}. All odd moments vanish, $m_0=1$ and
\begin{equation}\label{eq:moments}
 m_{2k}=\mathcal A^k(2k)!\int_{0<x_1<\cdots<x_{2k}<1}
             \prod_{i<j}d(x_j-x_i)^{(-1)^{i+j}/4}\,\dd^{2k}x .
\end{equation}

\begin{theorem}[Critical crossover]\label{thm:ising}
The moments \eqref{eq:moments} determine a symmetric non-Gaussian law $W$. For a constant $C$ independent of $k,N$,
\begin{equation}\label{eq:momenterror}
       |\E W_N^{2k}-m_{2k}|
           \le k^2 C^k (2k-1)!!\, N^{-3/4},\qquad k\ge1 .
\end{equation}
In fact, for every fixed $k\ge1$ there is the expansion
\begin{equation}\label{eq:lead}
 \E W_N^{2k}=m_{2k}+\binom{2k}{2}\rho_* m_{2k-2}N^{-3/4}
                       +O_k(N^{-3/2}),
\end{equation}
where $\rho_*<0$ is given by \eqref{eq:residual}. Thus the exponent is sharp at every even order. Let $t=uN^{1/8}$ and $\widetilde\Phi^H_{N,t}=\U^H_{-tb/a_{0,N}}\circ\Phi^H_{N,t}$. Then for each fixed $h,U>0$,
\begin{equation}\label{eq:critical}
 \sup_{0\le u\le U,\;\|H\|\le h}
 \left\|\widetilde\Phi^H_{N,t}-\E\U^H_{u\beta W/a_0}\right\|_\diamond
                  =O_{h,U}(N^{-5/8}).
\end{equation}
The same error holds in output trace norm for the controlled protocols, comparing the original evolution to the single draw of rate $b/a_{0,N}+\beta N^{-1/8}W/a_0$. For each real $\lambda\ne0$,
\begin{equation}\label{eq:norevival}
                  |\varphi(\lambda)|<1,\qquad
                  \varphi(z)=\E e^{-\ii z W}.
\end{equation}
Thus every fixed nonzero energy gap detects failure of deterministic time at every $u>0$, uniformly for $u$ in compact subsets of $(0,\infty)$. At $t=o(N^{1/8})$ the mean rate is sufficient.
\end{theorem}

We first derive the lattice expansion, then pass to the channel. The distinction between static and dynamic errors will matter. The expansion in \eqref{eq:lead} concerns the static magnetization.

\subsection{Exact endpoint formula and a uniform two-point estimate}

Write $\langle\cdot\rangle$ for ground expectation and $C_N(r)=\langle Z_0Z_r\rangle$, with $C_N(0)=1$. For $0\le n_1\le\cdots\le n_{2k}<N$ we claim
\begin{equation}\label{eq:endpoints}
 \left\langle\prod_{i=1}^{2k}Z_{n_i}\right\rangle
              =\prod_{i<j} C_N(n_j-n_i)^{(-1)^{i+j+1}} .
\end{equation}

We recall the diagonalization to specify the boundary condition and normalization \cite{pfeuty}. In the $Z$ basis the spin flips connect all configurations, with negative off-diagonal entries in $A_N$. Perron--Frobenius gives a strictly positive unique ground vector, even under $\prod_jX_j$. In particular all odd spin moments vanish. Use Majorana operators
\[
 p_j=\Big(\prod_{l<j}X_l\Big) Z_j,\qquad
 q_j=\Big(\prod_{l<j}X_l\Big) Y_j.
\]
Then $X_j=\ii p_jq_j$, $Z_jZ_{j+1}=\ii q_jp_{j+1}$ with the antiperiodic convention $p_N=-p_0$ in the even sector. The nonconstant Hamiltonian is $-\ii q^{\mathsf T} M p$ with $(Mp)_j=p_{j+1}-p_j$. Its unconstrained fermionic minimum has even parity. Indeed deform $M$ from $-I$ to $S-I$, with $S$ the antiperiodic shift, along $vS-I$, $0\le v\le1$. No singular value vanishes, so the unique minimum keeps the parity of the all-$X$ positive state.

An orthogonal singular value decomposition into independent Majorana pairs gives energy $-\sum_k|e^{\ii k}-1|$ and covariance $\langle\ii q_i p_l\rangle=(M(M^{\mathsf T}M)^{-1/2})_{il}$. The antiperiodic momenta are $k=(2j+1)\pi/N$, $0\le j<N$. Summing gives
\[
 a_{0,N}=c-\frac{2}{N\sin(\pi/(2N))}=a_0+O(N^{-2}),
\]
\[
 \langle\ii q_i p_{j+1}\rangle
 =\frac2N\sum_{0<k<\pi}\sin((j-i+1/2)k)
 =\frac1{N\sin(\pi(j-i+1/2)/N)} .
\]
Off-diagonal $p,p$ and $q,q$ contractions vanish. Multiplying the bonds on the disjoint integer intervals $[n_1,n_2),\ldots,[n_{2k-1},n_{2k})$ gives the spin product. Wick's rule for the paired ground state therefore gives the principal determinant of this last kernel on the union of bonds.

The trigonometric Cauchy determinant (apply the ordinary Cauchy formula to the exponentials) gives one factor $C_N(1)=1/(N\sin(\pi/(2N)))$ per bond and, for two bonds at separation $l$, a factor
\[
 G_N(l)=\frac{\sin^2(\pi l/N)}
 {\sin(\pi(l-1/2)/N)\sin(\pi(l+1/2)/N)}
       =\frac{C_N(l+1)C_N(l-1)}{C_N(l)^2}.
\]
The latter equality follows by taking a single interval, for which
$C_N(r)=C_N(1)^r\prod_{l=1}^{r-1}G_N(l)^{r-l}$. For two intervals $[a,b),[c,d)$ with $b\le c$, the product over cross pairs telescopes to
$C_N(d-a)C_N(c-b)/(C_N(c-a)C_N(d-b))$. This proves \eqref{eq:endpoints}. Coincident endpoints cancel on both sides.

We next show, uniformly for $1\le r<N$ and $r_*=\min(r,N-r)$, that
\begin{equation}\label{eq:two}
       \log C_N(r)=\log\mathcal A-\tfrac14\log(Nd(r/N))+O(r_*^{-2}) .
\end{equation}
By reflection it suffices to take $r\le N/2$. The infinite-size product at fixed $r$ is
\[
 C_\infty(r)=(2/\pi)^r\prod_{j=1}^{r-1}
                 (1-1/(4j^2))^{j-r}.
\]
Put $L_j=\log(1-1/(4j^2))$. Euler's sine product gives $\sum_j L_j=\log(2/\pi)$. Thus
\[
 \log C_\infty(r)=\sum_{j<r}(jL_j+1/(4j))-\tfrac14 H_{r-1}
                       +r\sum_{j\ge r} L_j .
\]
The first tail is $O(r^{-2})$. The harmonic number is $\log r+\gamma-1/(2r)+O(r^{-2})$, and the last term is $-1/4-1/(8r)+O(r^{-2})$. The terms of order $1/r$ cancel.

For $f_N(x)=\log(\sin(\pi x/N)/(\pi x/N))$ extended at zero, set
$\Delta_v^2 f(x)=f(x+v)+f(x-v)-2f(x)$. The two products give
\[
 \log\frac{C_N(r)}{C_\infty(r)}
      =-r f_N(1/2)-\sum_{j<r}(r-j)\Delta_{1/2}^2 f_N(j) .
\]
Here and below such sums start at $1$. Compare with
$f_N(r)=r f_N(1)+\sum_{j<r}(r-j)\Delta_1^2 f_N(j)$.
Since $f_N$ is even and $\|f_N^{(4)}\|_\infty=O(N^{-4})$ on the half-ring, the log ratio is $-f_N(r)/4+O(r^2/N^4)$. This proves \eqref{eq:two}.

\subsection{An error bound for all moments}

On the unit cube in $2k$ variables set
\[
 F_N(x)=N^{k/4}\left\langle\prod_{j=1}^{2k}Z_{\lfloor Nx_j\rfloor}\right\rangle ,
 \qquad \delta_{ij}=\dist(x_i-x_j,\mathbb Z).
\]
Let $F$ be the symmetric extension of the integrand in \eqref{eq:moments}, including $\mathcal A^k$ but excluding $(2k)!$. Off the diagonals, \eqref{eq:endpoints} and \eqref{eq:two} give $F_N\to F$, since $\sum_{i<j}(-1)^{i+j+1}=k$. The integrals over the cube are $\E W_N^{2k}$ and $m_{2k}$.

For a constant independent of $N,k$ we have almost everywhere
\begin{equation}\label{eq:pairing}
 0\le F_N,F\le C^k\sum_{P}\prod_{\{i,j\}\in P}\delta_{ij}^{-1/4}
\end{equation}
where $P$ ranges over pairings. We give the justification because a separate constant for each moment would not by itself imply the channel error below. For the classical zero-field ferromagnetic Ising model the even correlation is bounded by the sum of products of two-point correlations over pairings \cite{ADC}. In the current expansion each edge of coupling $J$ has weight $J^n/n!$ for multiplicity $n$, and the sources are the vertices of odd degree. For an even set $S$, overlay currents of sources $S$ and $\varnothing$. Each fixed $i\in S$ connects to some other $j\in S$. Bound by the sum over $j$ and switch colors along an $i,j$ path chosen from the combined graph. For a fixed combined multigraph with labeled parallel edges this bijects the colorings with sources $S,\varnothing$ and $S\setminus\{i,j\},\{i,j\}$ on the connectivity event. Counting labels supplies the binomial factors of the weights. Dropping that event and dividing by the square of the sourceless sum gives the recursion
\[
 \langle\sigma_S\rangle\le\sum_{j\in S\setminus\{i\}}
     \langle\sigma_i\sigma_j\rangle
     \langle\sigma_{S\setminus\{i,j\}}\rangle .
\]
Iteration proves the bound. Repeated vertices can be paired off first.

The Trotter product for the thermal state of \eqref{eq:ising} gives precisely such a classical ferromagnet for equal-slice $Z$ observables. A step of size $\eta>0$ gives horizontal coupling $\eta$ and vertical coupling $\tfrac12\log\coth\eta$ from the matrix entries of $e^{\eta X}$. Take the Trotter limit and then zero temperature. Equation \eqref{eq:two} gives the required pair bound $N^{1/4}C_N(|\lfloor Nx_i\rfloor-\lfloor Nx_j\rfloor|)\le C\delta_{ij}^{-1/4}$, using $C_N\le1$ when $\delta_{ij}\le 2/N$. This proves \eqref{eq:pairing} for both functions by passage to the limit.

Where every $\delta_{ij}>2/N$, the logarithmic error of each normalized pair factor in \eqref{eq:endpoints} is bounded by $C/(N\delta_{ij})$, by \eqref{eq:two} and the displacement of the endpoints by rounding. Using $|a-b|\le(a+b)\min(1,|\log(a/b)|)$ for positive $a,b$ and the trivial estimate elsewhere yields
\[
      |F_N-F|\le C(F_N+F)
               \sum_{i<j}\min(1,(N\delta_{ij})^{-1}) .
\]
For a given pairing and a term $\{i,j\}$ of the sum, a paired edge costs at most
\[
 2\int_0^{1/2}x^{-1/4}\min(1,1/(Nx))\,\dd x=O(N^{-3/4}).
\]
If the edge is unpaired, first integrate the two partners of $i,j$. Their integrals are independent of $x_i,x_j$, and the remaining cost is $O((1+\log N)/N)=O(N^{-3/4})$. All other edges contribute at most a constant per edge. Counting pairings and choices of $\{i,j\}$ proves \eqref{eq:momenterror}.

In particular $\E W_N^{2k}$ and $m_{2k}$ are bounded by $C^k(2k-1)!!$. The second moment gives tightness, the higher bounds give convergence of moments along weakly converging subsequences, and the entire moment series determines the law uniquely. The characteristic functions converge locally uniformly on $\C$ and have growth bounded by $\exp(C|z|^2/2)$. In particular,
\begin{equation}\label{eq:amplitude}
 V=m_2=\mathcal A\int_0^1 d(x)^{-1/4}\,\dd x
   =\mathcal A\,\pi^{-1/4}\frac{\Gamma(3/8)}{\Gamma(7/8)},\qquad
 \Var b_N=\beta^2 N^{-1/4}\big(V+O(N^{-3/4})\big).
\end{equation}

\subsection{Sharpness of the second-moment error}

The equal-time sum $\sum_{r=0}^{N-1} C_N(r)$ is the quantity in the scaling ansatz of \cite[Eq.~(36)]{CPV}. An additive background there gives a relative correction of order $N^{-3/4}$ here. We compute its coefficient directly. Set
\[
 z_{1/4}=\lim_{M\to\infty}
        \left(\sum_{r=1}^{M-1} r^{-1/4}-\tfrac43 M^{3/4}\right).
\]
Then
\begin{equation}\label{eq:residual}
 \lim_{N\to\infty}N^{3/4}(\E W_N^2-V)
 =1+2\mathcal A z_{1/4}
    +2\sum_{r=1}^\infty\big(C_\infty(r)-\mathcal A r^{-1/4}\big)<0.
\end{equation}
Indeed translation invariance gives $N^{3/4}\E W_N^2=\sum_{r=0}^{N-1}C_N(r)$. Keep the $r=0$ term. For the others subtract $\mathcal A(Nd(r/N))^{-1/4}$. The residual is bounded by $Cr_*^{-9/4}$ by \eqref{eq:two}, so dominated convergence at the two ends gives the series in \eqref{eq:residual}. To compare the subtracted sum with $N^{3/4}V$, the function
\[
 d(x)^{-1/4}-x^{-1/4}-(1-x)^{-1/4}
\]
extends with bounded variation to $[0,1]$ by the sine expansion. Its Riemann error after scaling is $O(N^{-1/4})$. Each endpoint singularity contributes $\mathcal A z_{1/4}$.

For the sign put $g_r=\log C_\infty(r)+\tfrac14\log r-\log\mathcal A$. For $r\ge2$,
\[
 \Delta_1^2g_r=-\log(1-1/(4r^2))+\tfrac14\log(1-1/r^2)<0
\]
by strict concavity of the logarithm. Since $g_r\to0$, the successive increments are positive and $g_r<0$. Thus every summand is negative and $\mathcal A>C_\infty(1)=2/\pi$. Finally the trapezoidal sum for $f(x)=x^{-1/4}$ on $[1,M]$ exceeds its integral by an increasing error bounded by $\int_1^\infty f''(x)\,\dd x/8=1/32$, by the unit-interval error kernel $(x-j)(j+1-x)/2$. Hence $z_{1/4}$ exists and is at most $1/2-4/3+1/32=-77/96$. In particular $1+2\mathcal A z_{1/4}<1-77/(24\pi)<0$. This proves \eqref{eq:residual}. We next show how this one coefficient controls all even moments.

\subsection{The leading correction at every even order}\label{sec:cell}

Let $\rho_*$ denote the negative constant on the right of \eqref{eq:residual}. First,
\begin{equation}\label{eq:tworate}
       \Delta_N:=\E W_N^2-V=\rho_* N^{-3/4}+O(N^{-2}).
\end{equation}
Here are the remainder details. For $r\le N/2$ the log ratio proved after \eqref{eq:two} and $f_N(r)=O(r^2/N^2)$ show that
\begin{align*}
 C_N(r)-\mathcal A(Nd(r/N))^{-1/4}
   &=C_\infty(r)-\mathcal A r^{-1/4}\\
   &\quad+O(N^{-2}r^{-1/4}+N^{-4}r^{7/4}).
\end{align*}
The sum of these errors, the omitted infinite tail and the correction for counting the midpoint only once are $O(N^{-5/4})$. In the singularity subtraction the regular remainder has endpoint values $-1,-1$ and integrable second derivative. Its sum over interior nodes minus $N$ times its integral is $1+O(N^{-1})$ by the trapezoidal rule. The prefactor is $N^{-1/4}$. Each singular sum after subtracting its integral gives $z_{1/4}-N^{-1/4}/2+O(N^{-5/4})$, by the same unit trapezoidal kernel on $[N,\infty)$. The two endpoint terms cancel the regular contribution of order $N^{-1/4}$. Dividing by $N^{3/4}$ proves \eqref{eq:tworate}.

We claim the following uniform refinement of \eqref{eq:momenterror}:
\begin{equation}\label{eq:allorders}
 \left|\E W_N^{2k}-m_{2k}-\binom{2k}{2}\Delta_N m_{2k-2}\right|
          \le k^4 C^k(2k-1)!!\,N^{-3/2}.
\end{equation}
The case $k=1$ is an identity. The point of the subtraction is that the dominant error comes from one pair of nearly coincident endpoints. Two distinct pairs cost an extra factor $N^{-3/4}$, even if they have a common endpoint.

\paragraph{Averaging within each cell.}
Partition the cube into products of half-open intervals of length $1/N$. Write a bar for the average on one such cell, $v$ for its center and, for an edge $f=\{i,j\}$, put
\begin{align*}
 P_f&=\mathcal A d(x_i-x_j)^{-1/4},\qquad
 P_{N,f}=N^{1/4} C_N(|\lfloor Nx_i\rfloor-\lfloor Nx_j\rfloor|),\\
 q_f&=1/\max(1,N\dist(v_i-v_j,\mathbb Z)).
\end{align*}
Write $G_f$ for the continuum correlation on the remaining $2k-2$ variables, with $G_f=1$ for an empty set, and $\Delta P_f=P_{N,f}-P_f$. By \eqref{eq:two} and symmetric cell averaging,
\begin{equation}\label{eq:cellpair}
 |\overline{\Delta P_f}|\le Cq_f^2\overline{P_f},\qquad
 \overline{|\Delta P_f|}\le Cq_f\overline{P_f}.
\end{equation}
For center separations at least two mesh steps, the relative first and second derivatives of $P_f$ in mesh units are $O(q_f)$ and $O(q_f^2)$ throughout the cell, and the linear term averages to zero. At equal or neighboring indices both $P_{N,f}$ and $\overline{P_f}$ are comparable to $N^{1/4}$ by integration of the singularity. This proves both bounds.

Choose an edge $e$ of minimum circular center distance. Put $\eta=\sum_{f\ne e}q_f$ and denote the pairing sum on the right of \eqref{eq:pairing}, without $C^k$, by $\mathcal B$. We prove
\begin{equation}\label{eq:cellbound}
 \left|\overline{F_N-F-\sum_f \Delta P_f G_f}\right|
       \le C^k \overline{\mathcal B}\,(\eta^2+q_e\eta).
\end{equation}
The terms $f\ne e$ are bounded individually by $C^k q_f^2\overline{\mathcal B}$ using independence of the cell coordinates of $P_f$ and $G_f$, \eqref{eq:cellpair}, and \eqref{eq:pairing} for $G_f$. Their sum costs at most $C^k\eta^2\overline{\mathcal B}$. For $\eta\ge1/4$, the other three terms are bounded directly by \eqref{eq:pairing} and \eqref{eq:cellpair}. Assume henceforth that $\eta<1/4$.

\paragraph{Cancellation at the closest pair.}
The two closest endpoints are adjacent in circular order, with opposite signs in the alternating product. Circular relabeling preserves all exponents. Write $B=F/P_e$, extending across coincidence of these two endpoints by continuity. Apart from this pair, all center separations exceed four mesh steps. Along a displacement within the cell the first two directional derivatives of $\log B$ in mesh units are bounded by $C\eta,C\eta^2$, respectively, wherever the ordering is fixed. This follows by differentiating the logarithms of the remaining chord lengths. At a crossing of the chosen endpoints, their interactions with each remaining point cancel at equality, and the first derivative bound holds on either side. The same bounds for $\log G_e$ hold without any crossing. Consequently
\begin{align*}
 |B-B(v)|+|G_e-G_e(v)|&\le C\eta(B(v)+G_e(v)),\\
 |\overline B-B(v)|&\le C(\eta^2+q_e\eta)B(v),\\
 |F_N/P_{N,e}-B(v)|&\le C\eta^2 B(v).
\end{align*}
For the second line use midpoint cancellation unless the two indices coincide, when $q_e=1$ suffices. For the third line apply \eqref{eq:two} to the remaining factors with total log error $O(\sum_{f\ne e}q_f^2)$. If the chosen indices coincide, the endpoint cancellation is exact.

At the center, the factors joining the closest pair to the other points have log sum bounded in modulus by $C\eta/q_e$. Indeed compare the two log chord lengths to each remaining point along the empty short arc. Its length is at most $1/(Nq_e)$, and the distance to the remaining point along this arc is bounded below by the smaller of its two endpoint distances. Thus
\[
          |B(v)-G_e(v)|\le C(\eta/q_e)(B(v)+G_e(v)).
\]
Now use the identity
\[
 F_N-F-\Delta P_e G_e=F_N-P_{N,e} B+\Delta P_e(B-G_e).
\]
For the first term on the right use the bounds on $\overline B$ and $F_N/P_{N,e}$. For the last product take the center value of $B-G_e$ times $\overline{\Delta P_e}$ and bound the variation by the second estimate of \eqref{eq:cellpair}. The resulting common factor $\overline{P_e}(B(v)+G_e(v))$ is at most $C^k\overline{\mathcal B}$ by comparability throughout the cell and the pairing bounds for $F$ and $P_eG_e$. This proves \eqref{eq:cellbound}.

\paragraph{Integrating two distinct edges.}
Since $q_e$ is maximal, $\eta^2+q_e\eta\le C\sum_{f\ne g}q_f q_g$. On the cell $q_f\le2\min(1,1/(N\delta_{ij}))$ for $f=\{i,j\}$. For any $a,b$ on the circle,
\[
 \int_0^1\min\left(1,\frac1{N\dist(x-a,\mathbb Z)}\right)
        \dist(x-b,\mathbb Z)^{-1/4}\,\dd x\le C N^{-3/4}.
\]
By layer integration of the two factors, the intersection of their level arcs is maximal for concentric arcs. The resulting integral was estimated above. The bound holds also without the singular factor. For each pairing, integrate an endpoint of $f$ absent from $g$ with its pairing factor. Next integrate an endpoint of $g$, with its pairing factor if still present. Remaining paired integrals are bounded by a constant per pair. Thus each pair of distinct edges costs $C^kN^{-3/2}$. There are $O(k^4)$ such pairs. Finally, $\int\Delta P_fG_f=\Delta_N m_{2k-2}$ by factorization. Summation proves \eqref{eq:allorders}.

For each fixed $k\ge1$ the leading coefficient is strictly negative. Summing the expansion gives, locally uniformly in $z\in\C$,
\begin{equation}\label{eq:cfcorrection}
 \E e^{-\ii zW_N}
   =\left(1-\frac{\rho_*z^2}{2N^{3/4}}\right)\varphi(z)
        +O(N^{-3/2}).
\end{equation}
In particular the leading term in the logarithm near zero changes only the variance. Every fixed cumulant of order at least three has error $O(N^{-3/2})$ by analytic differentiation.

\subsection{Passage to the channel and strict loss of coherence}

At $t=uN^{1/8}$ the bound \eqref{eq:freeze} is $O_{h,U}(N^{-5/8})$. The static rate is $b/a_{0,N}+\beta N^{-1/8}W_N/a_{0,N}$. Replacing only the last denominator by $a_0$ costs $O_{h,U}(N^{-2})$ by the first absolute moment bound. In the interaction picture of the deterministic rate and the common pulses, the coefficient of $y^j$ in the output map for correction $\beta N^{-1/8}y/a_0$ has diamond norm at most
\[
                       (2hU|\beta|/a_0)^j/j! .
\]
Indeed each commutator has norm at most twice the Hamiltonian norm, and the ordered time simplex contributes $t^j/j!$. This estimate holds also after the final partial trace. The moment bounds justify integration termwise. Odd terms vanish. For $j=2k$ the sum of the errors is bounded by
\[
 N^{-3/4}\sum_{k\ge1} k^2
          \frac{\big(C(2hU|\beta|/a_0)^2/2\big)^k}{k!}.
\]
This proves the controlled comparison and \eqref{eq:critical}. More precisely, for the static output map $\mathcal M_N(y)$ with the indicated drift and correction, \eqref{eq:allorders} gives
\[
 \E\mathcal M_N(W_N)=\E\mathcal M_N(W)+
       \frac{\rho_*}{2N^{3/4}}\E\mathcal M_N''(W)
       +O_{h,U}(N^{-3/2})
\]
in diamond norm, by the same series with $k^4$ in place of $k^2$ and \eqref{eq:tworate}. The available dynamic error bound $O_{h,U}(N^{-5/8})$ decays more slowly, so this expansion does not give the first correction of the evolving clock. For $u\to0$ the centered contribution vanishes uniformly by the first moment bound.

It remains to check that the limiting law produces genuine phase spread at every nonzero frequency. First, $W$ is non-Gaussian and has unbounded support. For four cyclically ordered distinct points put $d_{ij}=d(x_j-x_i)$. Ptolemy's identity gives
\[
 \frac{d_{13}d_{24}}{d_{12}d_{14}d_{23}d_{34}}
          =\frac1{d_{12}d_{34}}+\frac1{d_{14}d_{23}} .
\]
The fourth root of the left side is $F/\mathcal A^2$. It is strictly smaller than the sum of the three Gaussian pairing terms with their common factor $\mathcal A^2$ removed. Integration gives $m_4<3V^2$. For general $k$ group adjacent points into intervals. The cross factor of any two intervals, relabeled $1,2,3,4$, is $(d_{13}d_{24}/(d_{14}d_{23}))^{1/4}>1$. Thus
\[
 F\ge\mathcal A^k\prod_{j=1}^k d(x_{2j}-x_{2j-1})^{-1/4}
      \ge \mathcal A^k k^{k/4}
\]
on the ordered simplex, by the arithmetic-geometric mean inequality for its interval lengths. This lower bound for $m_{2k}$ excludes bounded support.

Next all zeros of $\varphi$ are real. In the ferromagnetic Trotter representation apply the multivariate Lee--Yang theorem \cite{Ruelle} with field $-\ii z N^{-7/8}$ on the observed slice. For $\Im z>0$ use strictly positive real fields elsewhere and let them decrease to zero. The opposite half-plane follows by spin flip. Hurwitz's theorem preserves nonvanishing in both half-planes through this limit and the Trotter and ground-state limits. At fixed $N$ convergence is locally uniform since there are finitely many possible slice magnetizations. The entire functions are normalized to one at zero and no limit is identically zero. The locally uniform convergence just proved gives the assertion for $\varphi$.

If $|\varphi(\lambda)|=1$ at $\lambda\ne0$, the phase at $L=|\lambda|$ is a constant of modulus one almost surely, whence $\varphi(z+L)=c_1\varphi(z)$ with $|c_1|=1$. There are only finitely many zeros $z_j$ in $[0,L)$, counted with multiplicity. The function
\[
                  Q(z)=\prod_j\sin(\pi(z-z_j)/L)
\]
has precisely the same zeros with multiplicity, allowing the empty product. By Hadamard factorization for entire functions of order at most two, $\varphi/Q=e^P$ with $P$ a polynomial of degree at most two. Quasiperiodicity makes $P(z+L)-P(z)$ constant and purely imaginary, so $P$ is affine with imaginary slope. Then $\varphi$ is a finite sum of exponentials with real frequencies. Uniqueness of Fourier transforms would give a finitely supported law, a contradiction. This proves \eqref{eq:norevival}.

For a balanced superposition across the gap $\omega\ne0$, the limiting trace-norm distance to any deterministic phase is at least $1-|\varphi(u\beta\omega/a_0)|$. Continuity gives a strictly positive minimum on every compact interval bounded away from zero. Equation \eqref{eq:critical} transfers this separation to large $N$. This completes the proof of Theorem~\ref{thm:ising}. The exclusion concerns the limiting law on this scale. It places no restriction on recurrences of a fixed finite ring at much later times.

\section{Discussion}

The word \emph{common} has two consequences. Changes of the probe energy origin at fixed reference operators must leave each gap response unchanged, and the same scalar history must account for successive observations. The finite classification tests the first requirement for a full energy band. The large-system construction treats the second requirement in an output norm that includes the measurement record. Determinism then depends on the preparation through a relative density. At criticality even a unique ground state can give a nontrivial distribution at a growing observation time.

The macroscopic estimates concern bounded probe energies, local extensive reference generators and initially independent probes. Direct access to the reference, initial correlations and a physical implementation of the controls by an autonomous apparatus require separate analysis. Theorems~\ref{thm:path} and~\ref{thm:duration} give a sharp duration for general local preparations. The optimal duration for a fixed homogeneous interaction or for restricted preparation classes remains open here, as does the best dynamic convergence rate in \eqref{eq:critical}.

The duration statements answer different operational questions. In particular, a failure of deterministic calibration may occur while one random history still describes every allowed intervention.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.26\linewidth}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}p{.39\linewidth}@{}}
\toprule
Preparation & Comparison & Time dependence for fixed $h>0$\\
\midrule
Arbitrary local model & One increasing path law & Uniform for $T=o(N^{1/(d+2)})$. Failure is possible at that scale.\\[3pt]
Stationary, summable relative correlations & One deterministic mean path & Uniform for $T=o(\sqrt N)$. Product spins can fluctuate on the boundary scale.\\[3pt]
Any ground sector & One random constant rate & Uniform for $T=o(N^{1/3})$. This is a sufficient window.\\[3pt]
Critical ring of \eqref{eq:ising} & Deterministic calibration & Valid for $t=o(N^{1/8})$. Each fixed $u>0$ at $t=uN^{1/8}$ gives strict phase spread.\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Reproducibility.}
The accompanying script \texttt{RD09\_Checks\_v2.py} checks fixed-spacing detection, Gaussian pointer identities, the propagation and echo formulas of the duration example, and the Ising correlations by independent spin-basis diagonalization. It also tests the predicted second- and fourth-moment corrections. The proofs do not use the numerical checks.

\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (grant number 12571003).

\paragraph{Author contributions and use of AI.}
Yangcheng Li formulated the research question within the
\emph{Relational Dynamics} project and directed the investigation.
OpenAI ChatGPT assisted with literature searches and comparisons,
the development and checking of proofs and examples, the writing
and execution of verification code, and the drafting and revision
of the manuscript.

\medskip
\begingroup
\fontsize{10pt}{11.8pt}\selectfont

\endgroup
\end{document}